\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.20in,textheight=9.16in,centering]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,65,97}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Shiwei Chen},
 pdftitle={Dimension-Free Mixed-State Quantum Property Testing, Explicit Optical Gaussian Soundness, and Bond-Dimension Matrix Product State Bounds},
 pdfsubject={Quantum information theory},
 pdfkeywords={fidelity, Gaussian states, matrix product states, property testing}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\HH}{\mathcal H}
\newcommand{\G}{\mathcal G}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\mps}{\mathrm{MPS}}
\newcommand{\vac}{\mathrm{vac}}
\newcommand{\anti}{\mathrm{anti}}
\newcommand{\SO}{\mathrm{SO}}
\allowdisplaybreaks[1]
\title[Mixed-state testing and Gaussian soundness]{Dimension-Free Mixed-State Quantum Property Testing,\\
 Explicit Optical Gaussian Soundness,\\
 and Bond-Dimension Matrix Product State Bounds}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID: \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 22, 2026}

\begin{document}
\begin{abstract}
How many copies of a mixed state determine whether some pure model
state has large overlap with it? We turn a perfectly complete $r$-copy
test with linear pure-state rejection into a joint measurement using
$O(\Delta^{-(2r-1/2)})$ copies at squared-overlap gap $\Delta$,
independently of dimension and input rank. Above a fixed positive
floor the cost is $O(\Delta^{-2}\log(2/\Delta))$; for uniformly
separated models the logarithm disappears. The proof conditions one
column of a symmetric marginal. A weighted Schmidt-rank estimate
extends the method to mixed inputs on $k$ sites with arbitrary local
dimensions and open-chain bond bound $\chi$, at cost
$O(k^2\chi^2\Delta^{-4}\log(2k\chi/\Delta))$.
For pure optical inputs a finite group comparison bounds the purity
defect of the difference output of a balanced beam splitter below by
$3/36608$ times the Gaussian infidelity, uniformly in modes and energy.
For fermions we give polynomial-time tests at fixed gap and a clique
reduction at inverse-polynomial gap.
\end{abstract}
\maketitle

\section{Testing a best pure approximation}\label{sec:intro}

A large eigenvalue of a density operator need not come with an
eigenvector of the desired form. Even the best rank-one approximation
within a prescribed model can point between eigenspaces. We study the
value of that approximation directly. Let $S$ be a nonempty family of
unit rays in a complex separable Hilbert space $\HH$. We identify a
ray with any unit representative and write
\[
 F_S(\rho)=\sup_{s\in S}\langle s,\rho s\rangle,\qquad
 F_S(x)=F_S(xx^*)\quad(\|x\|=1).
\]
The input is a supply of independent copies of an arbitrary normal
state $\rho$ (positive trace class, trace one). Given
$0\le g<f\le1$, put $\Delta=f-g$. One joint measurement must accept
if $F_S(\rho)\ge f$ and reject if $F_S(\rho)\le g$, with error at
most $1/16$ in either case. The test depends on $S,f,g$, uses only
the supplied systems, and need not find a maximizing ray. The score
uses squared overlaps with \emph{pure} comparators. For pure input the
trace distance to the rays is $\sqrt{1-F_S(x)}$; for mixed input the
overlap itself specifies our promise.

\subsection{From a pure test to all mixed thresholds}
Call a rejection effect $0\le R_0\le I$ on $r\ge2$ copies a
\emph{pilot} of power $\gamma$ with constant $0<c_0\le1$ if
\begin{equation}\label{eq:pilot}
 R_0 s^{\otimes r}=0\quad(s\in S),\qquad
 \langle x^{\otimes r},R_0 x^{\otimes r}\rangle
       \ge c_0(1-F_S(x))^\gamma \quad(\|x\|=1).
\end{equation}
A linear pilot has $\gamma=1$. Call the model separated if
$\|ss^*-zz^*\|_\infty\ge\eta>0$ for distinct rays. Here
$\|\cdot\|_\infty$ is operator norm and $\|\cdot\|_2$ is the
Hilbert--Schmidt norm on operators.

The proof follows one column $\sigma v$ of a symmetric marginal,
where $v$ purifies the input. Conditioning other slots can increase
its expected length, but the total increase is small when its
diagonal entry is small. Only the proof uses $v$; the measurement
acts on the supplied systems alone.

\newpage
\begin{theorem}[Mixed-state testing]\label{th:compiler}
For any $S$ admitting a linear pilot, the number of copies sufficient
at all thresholds is
\[
 O_{r,c_0}\bigl(\Delta^{-(2r-1/2)}\bigr).
\]
For $g\ge g_0>0$ it is $O_{r,c_0,g_0}(\Delta^{-2}\log(2/\Delta))$.
For separated $S$, writing $p=2r-3/2$, the bound improves to
\[
 O_{r,c_0,\eta}\bigl(\Delta^{-2}(g+\Delta)^{1-p}\bigr).
\]
For a pilot of any power $0<\gamma\le r$, the full range costs
$O_{r,c_0}(\Delta^{-2r})$. All bounds are uniform in input rank.
\end{theorem}

\begin{table}[!htbp]
\caption{Consequences for arbitrary mixed input. The entries are
sufficient copy counts up to constant factors. Write
$L=\log(2/\Delta)$; constants in the last column may depend on $g_0$.}
\label{tab:bounds}
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Pure comparator & $r$ & All thresholds & $g\ge g_0>0$\\
\midrule
Products, any number of sites & 2 & $\Delta^{-7/2}$ & $\Delta^{-2} L$\\
Fermionic Gaussians, either parity or union & 2 & $\Delta^{-7/2}$ & $\Delta^{-2} L$\\
Displaced fermionic Gaussians & 2 & $\Delta^{-7/2}$ & $\Delta^{-2} L$\\
Centered bosonic Gaussians or coherent rays & 2 & $\Delta^{-7/2}$ & $\Delta^{-2} L$\\
All pure bosonic Gaussians & 3 & $\Delta^{-11/2}$ & $\Delta^{-2} L$\\
Projective cosets, odd-order Weyl stabilizers & 4 & $\Delta^{-15/2}$ & $\Delta^{-2}$\\
General finite abelian Weyl stabilizers & 6 & $\Delta^{-23/2}$ & $\Delta^{-2}$\\
\bottomrule
\end{tabular*}
\end{table}

Table~\ref{tab:bounds} follows from the pilots proved in
Sections~\ref{sec:finite}--\ref{sec:bosons}. For the separated rows
the worst-case cost at fixed interior thresholds is
$\Theta(\Delta^{-2})$ as $\Delta$ decreases, allowing the system to
vary. Section~\ref{sec:lower} treats the distinct endpoint $g=0$.
Bao, Helsen and Nguyen \cite[Theorem~1.1]{BHN} already obtain fully
tolerant product testing independently of the number and dimensions
of the sites, with $2^{\widetilde O(\Delta^{-5})}$ copies and a
running-time guarantee. Iyer and Liang \cite[Theorem~1.2]{IL} treat
mixed stabilizer testing with power-separated thresholds. Bittel
et al.\ \cite[Theorem~IV.1]{Bittel} give adaptive single-copy tests
with a term linear in the number of qubits when the near threshold
satisfies $f\ge f_0>\sqrt{2/3}$. Our general bounds count joint copies;
we address gates separately in Section~\ref{sec:gates}.

\subsection{An optical observable and a rank constraint}
Two applications require more than a substitution into
Theorem~\ref{th:compiler}. In the first, the test is fixed in
advance. Split two identical pure inputs on a balanced beam splitter
and keep their difference output $\rho_-$. The rejection probability
of a SWAP test on two such outputs is $(1-\Tr\rho_-^2)/2$.
We prove, for every finite number of modes, that
\[
 1-\Tr\rho_-^2\ \ge\ \frac{3}{36608}(1-F_{\G}(\psi))
                   \ \ge\ \frac{1-F_{\G}(\psi)}{12288},
\]
where $\G$ includes displacement and squeezing. The proof compares
one reflection to a continuous rotation test through incidence
matrices of order at most seven. It works on the full Hilbert space.

In the second application no fixed-size linear pilot works uniformly
for bond $\chi\ge2$. An open-chain matrix product state (MPS) has
bond at most $\chi$ if its Schmidt rank at every prefix cut is at
most $\chi$. For $k\ge2$ and $\chi\ge1$, Theorem~\ref{th:mps} gives
\[
 O\bigl(k^2\chi^2\Delta^{-4}\log(2k\chi/\Delta)\bigr)
\]
independent of all finite physical dimensions. The proof controls
one common vector on every cut. Section~\ref{sec:length} gives the
two-sided lower bound $\Omega(k/(\Delta\log(2k)))$ at $g=1/2$
for every $\chi\ge2$, sufficiently large $k$ and
$0<\Delta\le1/4096$. Both hard ensembles consist of imperfect
approximations. In particular the bound applies at bond two.

\section{Conditioning one column}\label{sec:column}

\subsection{A support estimate suffices}
Fix a unit purification $v\in X=\HH\otimes E$ of $\rho$, with $E$
separable. Let $T=\{s\otimes e:s\in S,\ \|e\|=1\}$ and put
\[
 B_n=\text{projection onto }\overline{\operatorname{span}}
           \{s^{\otimes n}:s\in S\},\qquad
 V_n=\overline{\operatorname{span}}\{x^{\otimes n}:x\in T\}.
\]
Optimizing over the reference gives $F_T(v)=F_S(\rho)$.
Regrouping factors and polarizing reference powers gives
$V_n=\operatorname{ran}B_n\otimes\Sym^n E$.
Thus permutations fix vectors separately on the systems, the
references and the pairs. Slicing by any bounded bra on discarded
pairs leaves the smaller support, first on generators and then by
continuity. The same holds after conditioning or taking a partial
trace, by a countable basis expansion and trace-norm convergence.

For a fixed far input write $H_n$ for the supremum of
$h=\langle v,\omega_1 v\rangle$ over states $\omega$ supported on
$V_n$, where $\omega_j$ denotes a $j$-pair marginal. It decreases
weakly with $n$. Suppose $H_n\le g+e_n$ for nonnegative numbers
$e_n$. For $y=(B_m\otimes I)v^{\otimes m}$, system and pair
symmetry imply reference symmetry, hence $y\in V_m$. Its squared
norm is $p_m=\Tr B_m\rho^{\otimes m}$. Each contraction with $v$
reduces squared norm by a factor at most $H_n$ at remaining size
$n$. The last squared norm is $p_m^2$. Dividing for $p_m>0$ and
using the arithmetic mean gives
\begin{equation}\label{eq:moment}
 p_m\le\prod_{n=1}^m(g+e_n)\le(g+\bar e_m)^m,\qquad
 \bar e_m=\frac1m\sum_{n=1}^m e_n .
\end{equation}
The zero case is immediate.

\begin{lemma}[Testing by subset averages]\label{lem:subset}
If $\bar e_m\le\Delta/4$ uniformly on the far side and
$m\ge64/\Delta$, it suffices to use
$N=\lceil 8m/\Delta+1024/\Delta^2\rceil$ copies.
\end{lemma}
\begin{proof}
Average the placements of $B_m$ over the $m$-subsets of $N$ systems:
\[
 M=\binom Nm^{-1}\sum_{|J|=m}(B_m)_J,\quad
 s_*=(f-\Delta/4)^m,\qquad A=\ind_{[s_*/128,1]}(M).
\]
Accept on $A$. By \eqref{eq:moment} the far error is at most
$128[(g+\Delta/4)/(f-\Delta/4)]^m\le128e^{-m\Delta/2}<1/16$.
For each $z\in S$ put $Z=\sum_i(zz^*)_i$ and
$Q=\ind_{\{Z\ge N(f-\Delta/8)\}}$. Each model power is accepted,
so $M\ge\binom Zm/\binom Nm\ge s_*Q$: on that event each factor
of the falling-factorial ratio is at least $f-\Delta/8-m/N$.
With $D=I-A$ we get $DQD\le D/128$, hence
$\|DQ\|_\infty\le1/\sqrt{128}$ even when the projections do not
commute. On an input purification the norm outside $Q$ is at most
\[
 \frac{1}{2\sqrt N(\langle z,\rho z\rangle-f+\Delta/8)}
\]
when the denominator is positive, by the variance of a binomial
count. For near input take comparator values tending to $F_S(\rho)$.
The limiting bound is at most $1/8$, so the rejection probability
is at most $(1/\sqrt{128}+1/8)^2<1/16$. This includes $f=1$ and
suprema that are not attained.
\end{proof}

\subsection{The gain from conditioning}
On $s$ remaining pairs write $\sigma=\omega_1$ and set
\[
 h=\langle v,\sigma v\rangle,\quad a=\|\sigma v\|,\quad
 u=\sigma v/a,\quad t=a^2/h,\quad P=I-uu^* .
\]
At $h>0$, Cauchy--Schwarz and $\sigma^2\le\sigma$ give
$h\le t\le1$, $a=\sqrt{ht}$ and $|\langle v,u\rangle|^2=h/t$.
At zero put $a=t=0$; every conditional column then vanishes almost
surely. We use zero for the defects below on these histories.

\begin{lemma}[Directional gain]\label{lem:gain}
For $2\le j\le s$ let
$D_j=\|(P\otimes I)\omega_j(\ket v\otimes I)\|_2$,
the norm of an operator from the last $j-1$ slots to all $j$.
A finite measurement on those last slots gives conditional
marginals $\sigma_y$ such that, with $a_y=\|\sigma_yv\|$,
\begin{equation}\label{eq:gain}
 G=\E a_y-a\ge0,\qquad D_j^2\le648\,G(a+G).
\end{equation}
\end{lemma}
\begin{proof}
Write $d_{il}=P(\omega_j)_{il}v$ for the vector blocks in a basis
of the measured slots. Take a finite set of $b$ indices whose square
block contains at least half the squared norm. Let
$Z_y=p_yP\sigma_yv$ for outcome probability $p_y$. We compare two
measurements.

First choose independent uniform signs $\epsilon_i$ and use the two
effects $(I\pm\operatorname{diag}(\epsilon_i))/2$, extending the
diagonal by zero off the set. Keep the signs in the outcome,
including their probabilities. By subtraction $\sum_y\|Z_y\|$
dominates $\E\|\sum_i\epsilon_i d_{ii}\|$.
Second, on the selected indices use the effects
$4^{-b}\ket z\bra z$, where the $z_i$ independently range over
fourth roots of unity, with the complementary projection as an
extra outcome. These effects sum to the identity. The corresponding
lower bound is $\E\|\sum_{i,l}\bar z_i z_l d_{il}\|$.
Its second moment is the sum of the ordered off-diagonal squares
plus $\|\sum_i d_{ii}\|^2$, since even reversed off-diagonal
characters are orthogonal. The larger of the two second moments
is at least $D_j^2/4$.

For either random vector $Y$, $\|Y\|_{L^4}^2\le9\|Y\|_{L^2}^2$.
Indeed write a fourth root as $(\epsilon+i\epsilon')/(1+i)$ with
independent signs. Each real coordinate is a sign polynomial of
degree at most two. For a real polynomial $A+\epsilon B$ split at
the last sign, expansion and Cauchy--Schwarz give
$\|A+\epsilon B\|_4^2\le\|A\|_4^2+3\|B\|_4^2$. Induction gives
the factor $3^d$ in degree $d$. Sum over coordinates by the triangle
inequality in $L^2$ for their squares, then use monotone convergence.
Interpolation $\|Y\|_{L^2}^3\le\|Y\|_{L^1}\|Y\|_{L^4}^2$ gives
$\sum_y\|Z_y\|\ge D_j/18$ for the better measurement.

Finally $\E\sigma_y=\sigma$, so $G\ge0$ and
$\|P\sigma_yv\|^2\le2a_y(a_y-\Re\langle u,\sigma_yv\rangle)$.
Cauchy--Schwarz bounds the square of the mean norm by
$2(a+G)G$, as claimed.
\end{proof}

Each measurement discards the measured pairs. By symmetry the
successive $h$'s form a martingale. For initial value $H$, let
$A_i=\E a_i$ before step $i$. Then
$A_{i+1}-A_i=\E G_i$ and $A_i\le\sqrt H$. All choices are made on
a finite tree, only to prove the support bound.

\subsection{Occupation of the column direction}
Condition one slot on $v$, an event of probability $h>0$, and let
$\xi$ be the marginal of one remaining slot. We claim
\begin{equation}\label{eq:occ}
 \langle u,\xi u\rangle\ge\frac{st-1}{s-1}.
\end{equation}
Purify $\omega$ to $\Psi$ with an unused ancilla. On symmetric
slots write $b_w=\sqrt s(\bra w\otimes I)$, and on the remaining
$s-1$ slots let $N_u$ count hits on $u$. On a sector with $l>0$
hits, $b_u$ has norm $\sqrt l$ and reduces the count by one, so
$(N_u+1)^{-1/2}b_u$ is contractive; it kills the zero sector. Thus
\[
 s^2a^2=|\langle b_u\Psi,b_v\Psi\rangle|^2
 \le\|(N_u+1)^{1/2}b_v\Psi\|^2
 =sh\bigl(1+(s-1)\langle u,\xi u\rangle\bigr).
\]
These are counts on copies, irrespective of physical energy. If
$st\ge2r$, the vector $w=v\otimes u^{\otimes(r-1)}$ satisfies
\begin{equation}\label{eq:hits}
 \langle w,\omega_r w\rangle\ge h(t/2)^{r-1}.
\end{equation}
Indeed the conditional probability of $r-1$ hits is the expected
ratio $\binom{N_u}{r-1}/\binom{s-1}{r-1}$. Bound it below by the
expectation of $((N_u-r+2)_+/(s-1))^{r-1}$ and use convexity
and \eqref{eq:occ}. We write $x_+=\max(x,0)$.

\subsection{The linear estimate}
For the analysis replace $R_0$ by $I-B_r$ on the systems and
extend by the identity on references, calling the result $R$.
It kills $V_r$ and dominates both $R_0$ and the first-pair
antisymmetric projection on systems. For a density operator $\tau$
with top eigenpair $(\lambda,q)$ its rejection on $\tau^{\otimes r}$
is at least each of
\[
 (1-\Tr\tau^2)/2\ge(1-\lambda)/2,\qquad
 \lambda^r c_0(1-F_S(q)).
\]
The second estimate uses the positive spectral expansion. For
$\lambda\ge1/2$ average the bounds and use
$F_S(\tau)\ge\lambda F_S(q)$; for smaller $\lambda$ the first
suffices. In particular, with $c=2^{-r-1}c_0$,
\[
 \|\sqrt R\,u^{\otimes r}\|\ge\sqrt c\,d_u,\qquad
 d_u=\sqrt{1-F_T(u)}\ge(\sqrt{h/t}-\sqrt g)_+ .
\]
The last inequality follows by decomposing $u$ along each model
ray in $T$ and using $F_T(v)\le g$.

Set $\zeta=\omega_r w$ with $w$ as in \eqref{eq:hits}.
Symmetry and the union bound on commuting slot projections give
$\|(I-(uu^*)^{\otimes r})\zeta\|\le\sqrt r D_r$:
the first-slot norm is bounded by the rectangular operator's
Hilbert--Schmidt norm, and every slot gives the same norm.
Since $R\zeta=0$, we get
$\sqrt c\,d_u|\langle u^{\otimes r},\zeta\rangle|\le\sqrt r D_r$.
Consequently, if $h>tg$ and $st\ge2r$,
\[
 h(t/2)^{r-1}\le\sqrt r D_r
 \left(1+\frac{\sqrt{h/t}}{\sqrt c\,d_u}\right).
\]
Using $\sqrt{h/t}/d_u\le2h/(h-tg)$ gives
$D_r\gtrsim t^{r-1}(h-tg)_+$. Here and in the proof of
Theorem~\ref{th:compiler} comparison constants may depend on
$r,c_0$. The right side without its constant is at most $h\le a$.
Whether $G<a$ or $G\ge a$, \eqref{eq:gain} therefore yields
\begin{equation}\label{eq:increment}
 G\gtrsim t^{2r-5/2}h^{-1/2}(h-tg)_+^2
 \ge h^{2r-3}(h-\sqrt g\,a)_+^2
 \qquad(st\ge2r).
\end{equation}
The last step uses $t\ge h$ and $a=\sqrt{ht}$.

\begin{proposition}\label{prop:iterate}
With $p=2r-3/2$, the far-side support satisfies
\begin{equation}\label{eq:H}
 H_n\le g+C\min\{n^{-1/p},g^{1-p}/n\},
\end{equation}
omitting the second branch at zero.
\end{proposition}
\begin{proof}
Use $\lfloor n/(2(r-1))\rfloor$ steps of Lemma~\ref{lem:gain}
with $j=r$, leaving at least $n/2$ slots. Constants cover bounded
$n$. For initial value $H>g$ put
\[
 \delta=H-g,\qquad z_i=H-\sqrt g A_i
 \ge\delta/2+\sqrt g(\sqrt H-A_i).
\]
If $H\le256r/n$ the result follows directly. Otherwise apply
\eqref{eq:increment} only on histories with $h\ge H/32$, which
ensure $st\ge2r$.

If $\delta\ge H/2$, the omitted histories cost at most $H/32$
in the mean of $(h-\sqrt g\,a)_+$. Cauchy--Schwarz gives
$A_{i+1}-A_i\gtrsim H^{2r-3}\delta^2$. Summing within the budget
$\sqrt H$ gives $n\lesssim H^{-p}$, implying both bounds since
$g\le H$.

For $\delta<H/2$ prove the second branch by strong induction on
$n$ with constant $K$. If it fails choose a state with
$\delta>K g^{1-p}/n$. Every conditional $h$ is bounded by
$H_{\lceil n/2\rceil}\le g+2K g^{1-p}/n<g+2\delta$ by induction.
Thus $\E(H-h)_+=\E(h-H)_+\le\delta$. On omitted histories
$h\le(H-h)/31$, so the retained mean is at least
$z_i-\delta/31\ge z_i/2$. Now
\[
 A_{i+1}-A_i\gtrsim H^{2r-3}z_i^2,\qquad
 z_{i+1}^{-1}-z_i^{-1}\ge
 \frac{\sqrt g(A_{i+1}-A_i)}{z_i^2}.
\]
The final reciprocal is at most $2/\delta$. Since $g>H/2$ this
forces $n\delta\lesssim H^{1-p}\le g^{1-p}$, a contradiction for
large $K$. When $g\ge n^{-1/p}$ the second branch implies the
first. Otherwise $\delta<H/2$ gives $\delta<g<n^{-1/p}$.
\end{proof}

Averaging \eqref{eq:H} in \eqref{eq:moment} costs
$m=O(\Delta^{-p})$ by the integral bound
$\sum_{n\le m}n^{-z}\le m^{1-z}/(1-z)$ for $0<z<1$.
For $g\ge g_0>0$ the harmonic sum instead gives
$m=O_{g_0}(\Delta^{-1}\log(2/\Delta))$. We choose the constants
so that both requirements of Lemma~\ref{lem:subset} hold. This proves
the first two rates in Theorem~\ref{th:compiler}. A constant
prefactor in $p_m\le C F_S(\rho)^m$ cannot generally replace this
averaging: for all rays on a qubit and $\rho=I/2$, the symmetric
projector has trace $m+1$, giving $p_m=(m+1)2^{-m}$. This example
concerns the moment bound rather than the cost of every measurement.

\subsection{Summability for separated system rays}
Assume now that the system rays are separated. We prove
\[
 \sum_{s\ge1}(H_s-g)_+\lesssim g^{1-p}\qquad(g>0).
\]
Fix $z\in S$. Call a system factor orthogonal to $z$ an excitation.
For every unit $x\perp z$, the nearest model ray to
$\sqrt{1-\epsilon^2}\,z+\epsilon x$ is $z$ at sufficiently small
$\epsilon>0$, by the triangle inequality for projector distance.
Divide \eqref{eq:pilot} by $\epsilon^2$ and take the limit.
The constant term is killed, and the derivative of the power is
$\sqrt r$ times the normalized symmetric one-excitation vector.
These vectors fill the unit sphere of that sector. Thus the
compression of $R_0$ there is at least $c_0/r$, also after adjoining
ancillas.

Let $w_k$ denote the probability of $k$ system excitations on $s$
slots of a state supported on $V_s$. Purify and project the last
$s-r$ systems onto count $k-1$. The first $r$ systems are still
killed by $\sqrt{R_0}$. The zero component gives no image; the
one-excitation image cancels the sum of the higher images.
Contractivity on their joint input and separate system symmetry give
\[
 \frac{c_0}{r}\frac{r\binom{s-r}{k-1}}{\binom sk}w_k
 \le\sum_{j=2}^r
  \frac{\binom rj\binom{s-r}{k-1}}{\binom{s}{k+j-1}}w_{k+j-1}.
\]
Put $b=c_0/2^{r+4}$. For $s\ge r/b$ and $1\le k\le bs$,
$\binom sk/\binom{s}{k+j-1}\le(4b)^{j-1}$ by multiplying the
successive ratios. Hence $w_k\le\frac14\max_{2\le j\le r}w_{k+j-1}$.
Starting below $bs/2$ takes at least $\lfloor bs/(2(r-1))\rfloor$
steps to leave the range. Thus
$\sum_{1\le k\le bs/2}w_k\le Ce^{-c_1s}$ for some $c_1>0$.

Suppose the mean excitation fraction is at most $b/32$.
By Markov's inequality and the last estimate, $1-w_0\le1/4$ for
all large $s$. The zero projection $(zz^*)^{\otimes s}\otimes I$
preserves $V_s$, as is seen on generators. In this branch the
one-pair expectation of $vv^*$ is at most $\langle z,\rho z\rangle
\le g$; in the complementary branch it is at most $H_s$.
A single-slot operator connects zero only to counts zero and one,
so the cross term costs at most $2\sqrt{w_1}$. Enlarging constants
for small $s$ yields
\[
 h\le g+\tfrac14(H_s-g)_++Ce^{-c_2s}.
\]

To reach this estimate, call a history good if $h>g$,
$t\ge1-\epsilon_*$ and $d_u\le\epsilon_*$, for a sufficiently small
fixed $\epsilon_*>0$. The inequality $\sigma\ge t uu^*$ follows
by Cauchy--Schwarz for $\sigma$. Some $z\otimes e\in T$ therefore
has expectation at least
$(1-\epsilon_*)(1-2\epsilon_*^2)\ge1-b/32$ in $\sigma$.
We may choose $z$ separately on each history.

On any other history with $h>g$ and $s\ge2r/g$,
$G\gtrsim h^{2r-1}$. Indeed for $t<1-\epsilon_*$ use the first
bound of \eqref{eq:increment} with $h-tg\ge\epsilon_*h$. Otherwise
$d_u>\epsilon_*$, and the estimate on $\zeta$ before
\eqref{eq:increment} gives $D_r\gtrsim h$, hence
$G\gtrsim h^2/a\ge h^{3/2}$.

Take $T_0=\lceil C_0g^{-p}\rceil$, $b_0=(r-1)T_0$.
If $n\ge2b_0$, then $H_n\le2g$ by \eqref{eq:H}, and the next
$T_0$ steps retain at least $n/2\ge2r/g$ slots. At a uniformly
chosen premeasurement step the chance of a nongood history with
$h>g$ is at most $C\sqrt{2g}/(T_0g^{2r-1})\le1/4$ for large
$C_0$, by the gain budget. Write $E_n=(H_n-g)_+$. Use the
zero-branch estimate on good histories, $H_{n-b_0}$ on the exceptional
ones, and $g$ elsewhere. Preservation of the mean of $h$ gives
$E_n\le E_{n-b_0}/2+Ce^{-c_2n/2}$. Sum to a finite cutoff and
absorb half the sum. The first $2b_0$ terms cost
$O(b_0^{1-1/p})=O(g^{1-p})$ by \eqref{eq:H}. This proves
summability. For $g\ge\Delta$ take $m$ of order
$g^{1-p}/\Delta$ in Lemma~\ref{lem:subset}; for smaller $g$ use
the full-range estimate.

\subsection{Power-law rejection}
For $0<\gamma\le r$ weaken the power to $r$. With
$x=1-\lambda$ and $y=\lambda(1-F_S(q))$, the mixed reduction gives
$x/4+c_0 y^r/2\ge c_0 2^{-r-1}(x+y)^r$. Thus $d_u$ becomes
$d_u^r$ in the estimate on $\zeta$. For $h>tg$ insert
$d_u\ge(h-tg)/(2\sqrt{ht})$ to obtain, when $st\ge2r$,
\[
 D_r\gtrsim (t/h)^{(r-1)/2}(h-tg)_+^r
             \ge(h-\sqrt g\,a)_+^r .
\]
The middle expression is at most $ht^{r-1}$ since $h\le t$,
so the additive one in the estimate on $\zeta$ is harmless.

Use the same steps as in Proposition~\ref{prop:iterate}.
It suffices to consider $\delta\ge16r/n$. Histories with
$h<4r/n$ cost at most $\delta/4\le z_i/2$ in the positive part.
Jensen's inequality on the remainder, followed by \eqref{eq:gain},
gives
\[
 z_i^r\lesssim\E D_r\lesssim
  H^{1/4}\sqrt{A_{i+1}-A_i}.
\]
For $g<H/2$ sum the increments to get
$n\lesssim H\delta^{-2r}\le2\delta^{1-2r}$. Otherwise sum the
increments of $z_i^{1-2r}$, each at least
$(2r-1)\sqrt g(A_{i+1}-A_i)/z_i^{2r}$, with the same conclusion.
Thus $H_n\le g+O(n^{-1/(2r-1)})$. Averaging and applying
Lemma~\ref{lem:subset} proves the last assertion of
Theorem~\ref{th:compiler}.

\section{Products and two separated models}\label{sec:finite}

\subsection{Products}
On two copies project symmetrically at each site, as in the product
test of \cite[Section~2]{SW}. Its pass probability is at most
$(1+F_{\rm prod}(x))/2$. Indeed, Schmidt-decompose at the first
site as $x=\sum_i\sqrt{p_i}\ket i w_i$. In the local symmetric
basis the equal labels contribute $\sum_i p_i^2 p_{\rm pass}(w_i)$;
each unordered unequal pair contributes at most $p_i p_j$ since
$w_i,w_j$ are orthogonal. Induction from one site gives at most
$\frac12+\frac12\sum_i p_i^2 F_{\rm prod}(w_i)$, as required since
$p_i F_{\rm prod}(w_i)\le F_{\rm prod}(x)$. Every product square
passes. The constant is independent of the number of sites.

\subsection{Coset rays with a fixed multiplier}
Fix a finite group $G$ and a normalized circle-valued cocycle
$\alpha$:
\[
 \alpha(a,b)\alpha(ab,c)=\alpha(b,c)\alpha(a,bc),\qquad
 \alpha(1,a)=\alpha(a,1)=1.
\]
Use the left regular projective action
$L_a\ket b=\alpha(a,b)\ket{ab}$ on $\ell^2(G)$, so
$L_aL_b=\alpha(a,b)L_{ab}$. Our model comprises the common eigenrays
of $\{L_h:h\in H\}$ supported on $Hz$, over subgroups $H$ and
$z\in G$. Each has constant modulus there. The right-action
convention is obtained on the opposite group. Distinct rays on the
same support have different eigenvalue lists, hence are orthogonal:
the stabilizing translation subgroup is determined by $Hz$, and
one coordinate and the eigenvalues determine every other coordinate.
Distinct intersecting supports meet in a coset of the intersection
subgroup, of index at least two on at least one side. Thus distinct
squared overlaps are at most $1/2$.

\begin{proposition}\label{prop:coset}
These rays have a four-copy linear pilot with $c_0=1/8192$.
\end{proposition}
\begin{proof}
For unit $x$ set $p(a)=|x_a|^2$ and
$d(a)=\sqrt{1-|\langle x,L_ax\rangle|^2}$. This projector distance
is subadditive under multiplication and invariant under inversion;
the multiplier cancels. Measure two copies to get $a,b$ independently
from $p$, then SWAP-test $x$ and $L_{ab^{-1}}x$ on two fresh copies.
Rejection is $\delta/2$ where $\delta=\E d(ab^{-1})^2$; it vanishes
on the model.

For $\delta\le1/4096$ choose $z$ with
$\E_a d(az^{-1})^2\le\delta$, set $\tau=4\sqrt\delta$ and
$B=\{a:d(az^{-1})\le\tau\}$. Its mass is at least $15/16$,
also at zero. For $d(h)\le1/3$ the total variation bound from
measuring $x,L_hx$ gives $p(hB)\ge p(B)-1/3$, hence $B\cap hB$
is nonempty and $d(h)\le2\tau$. Since $4\tau<1/3$,
$H=\{h:d(h)\le1/3\}$ is a subgroup, with $p(Hz)\ge1-9\delta$.

Let $P$ project onto $Hz$. Average $L_hPxx^*PL_h^*$ over $H$.
The expectation in $x$ is at least $1-4\tau^2-18\delta$:
$P$ reduces each $L_h$, so deleting its complement costs at most
$9\delta$ in amplitude. The average has trace at most one and top
eigenvalue greater than $1/2$. Its unique top eigenline is invariant
under $H$ and supported on $Hz$. For a unit vector $y$ on this line
the eigenvalue equals $|\langle x,y\rangle|^2$, by the eigenvector
property under every $L_h$. Thus $1-F_S(x)\le82\delta$.
For $\delta>1/4096$ the asserted constant follows from $1-F_S(x)\le1$.
\end{proof}

\subsection{Weyl stabilizers}
Let $A$ be a finite abelian group of order $D$, and
$L=A\times\widehat A$. For $g=(a,\xi)$ put
$W_g\ket b=\xi(b)\ket{a+b}$. The commutator bicharacter
$[g,h]=\xi(c)\overline{\nu(a)}$ for $h=(c,\nu)$ is nondegenerate.
Our stabilizers are joint eigenrays of isotropic subgroups $H\le L$
of order $D$, where isotropic means $[H,H]=1$.
Removing the eigenphases makes the action on $H$ ordinary;
its average is a projection of trace one because nonidentity Weyls
have trace zero. The Weyls are trace-orthogonal, so rays from
distinct such groups have squared overlap at most
$|H\cap H'|/D\le1/2$. Different eigenlines for one group are
orthogonal. This proves the same separation as for cosets.

\begin{proposition}\label{prop:weyl}
Weyl stabilizers have a four-copy linear pilot for odd $D$ and a
six-copy linear pilot in general, with $c_0=1/8192$ in both cases.
\end{proposition}
\begin{proof}
Use the reflection construction of Gross, Nezami and Walter
\cite[(1.6), Theorem~3.11]{GNW}. Write $g=(u,v)$ in the
$2$-primary and odd-order parts of $L$ and set
$A_g=W_g\otimes W_g^*$. Use respectively
\[
 U=D^{-1}\sum_{g\in L} A_g^{\otimes2},\qquad
 U=D^{-1}\sum_{g\in L} A_g^{\otimes2}\otimes A_{(u,0)}.
\]
Indeed $A_g A_h=[g,h]A_{g+h}$ and $A_g^*=A_{-g}$.
The two primary parts pair trivially with one another.
In the odd case the multiplier of the summands is the square of
the bicharacter; in general it is the cube on the $2$-part and
the square on the odd part. These powers are nondegenerate on their
respective groups. Thus $U$ is self-adjoint and $U^2=I$:
at sum label $l$ the character sum over $g$ is zero unless $l=0$,
where it is $D^2$. Reject on its negative eigenspace.

Write $z_g=|\langle x,W_gx\rangle|^2$. Trace orthogonality gives
$\sum_g z_g=D$. On a stabilizer, $z_g=1$ on $H$ and zero elsewhere;
$H$ contains both primary components of each of its elements by
integer multiplication. Thus both tests pass with certainty.
In general the expectation of $U$ is at most
$D^{-1}\sum_g z_g^2=1-\delta$, so rejection is at least $\delta/2$.

Suppose $\delta\le1/4096$. Put $d(g)=\sqrt{1-z_g}$ and
$\tau=4\sqrt\delta$. Under the weights $z_g/D$ the mean square
of $d$ is $\delta$, so $B=\{d\le\tau\}$ has size at least $15D/16$.
If $d(h)\le1/3$, all elements of $B\cup(h+B)$ have distance
at most $1/3+\tau$, by subadditivity. Its size is at most
$D/(1-(1/3+\tau)^2)<2|B|$, so $d(h)\le2\tau$.
Again $H=\{d\le1/3\}$ is a subgroup. Each $W_hx$ is within
$2\sqrt2\,\tau$ of some phase times $x$. Comparing the two orders
of any pair in $H$ bounds the distance of its commutator phase
from one by $8\sqrt2\,\tau<1$. The same holds for all powers of the
phase. As the powers of a nontrivial root of unity average to zero,
$H$ is isotropic.

Now $H\subset H^\perp$ and $|H^\perp|=D^2/|H|$ by character
orthogonality. Hence $|H|$ divides $D$ and $|H|\ge15D/16$ forces
equality. In the simultaneous eigenbasis let $p_i$ be the
probabilities of $x$. Ratios of distinct eigenvalue lists are
nontrivial characters, giving
$\sum_i p_i^2=D^{-1}\sum_{h\in H}z_h\ge1-4\tau^2$.
The largest probability is at least this large. The remaining
case of larger $\delta$ is immediate.
\end{proof}

\section{Rotation tests and fermionic Gaussians}\label{sec:fermi}

We give the rotation arguments used here to specify the pilots
including their ambient spaces. The gradient and axis estimates
follow the approach of Yaghubi Rad et al.\ \cite{Rad},
Bri\"et et al.\ \cite[Theorems~3.4, 4.1, 5.2]{BCWW} and
West and Larocca \cite[Theorems~1--3]{WL}. For other pure-state
tests see Iyer et al.\ \cite{Iyer}.

\subsection{A gradient estimate}
Let $P$ be a swap-commuting orthogonal projection on two copies,
$p(x)=\langle x^{\otimes2},Px^{\otimes2}\rangle$, and
$T_3=(P_{12}+P_{13}+P_{23})/3$. Suppose
$\spec T_3\subset[0,a_0]\cup\{1\}$ for $a_0<2/3$ and
$G=\{x:\|x\|=1,\ p(x)=1\}$ is nonempty. Then
\begin{equation}\label{eq:gradient}
 1-p(x)\ge(1-3a_0/2)(1-F_G(x)).
\end{equation}
Indeed, writing $w=(I\otimes\bra x)Px^{\otimes2}$, the spherical
gradient for the real inner product is $4(w-px)$.
On $x^{\otimes3}$ the three diagonal and six cross terms give
$\langle T_3^2\rangle=(p+2\|w\|^2)/3$.
Positivity of $(T_3-I)(T_3-a_0 I)$ now gives
$\|\nabla p\|^2\ge16(p-3a_0/2)(1-p)$.
Above $3a_0/2$ follow the gradient upwards. The field is polynomial
with bounded multilinear coefficients and is Lipschitz on bounded
balls. Its extension satisfies
$\frac{d}{dt}\|x\|^2=8p(1-\|x\|^2)$, so the path stays on the
sphere and short-time Picard iterations continue globally even in
Hilbert space. Since $\dot p=\|\nabla p\|^2$, the value tends to one.
From initial value $p_0$ the length is at most
\[
 \int_{p_0}^1\frac{dt}{4\sqrt{(t-3a_0/2)(1-t)}}
 =\frac12\arcsin\sqrt{\frac{1-p_0}{1-3a_0/2}} .
\]
Completeness gives a limit in $G$. Infidelity to the limit is at
most squared chord length, hence squared path length. Use
$\arcsin y\le2y$ on $[0,1]$ to obtain \eqref{eq:gradient}.
At or below the threshold the estimate is immediate.

\subsection{Three orthogonal axes and four tetrahedral axes}
In an orthogonal sum of subrepresentations of tensor powers of the
vector representation of $\SO(3)$, allowing trivial factors,
let $P_u$ average the rotations about a unit axis $u$. Off the
common rotation invariants, the mean of the $P_u$ for three
orthogonal axes is at most $7/12$; for four axes with mutual inner
product $-1/3$ it is at most $2/3$.

To prove this, split a finite sector by invariant orthogonal
complements into irreducibles. On one summand choose a unit vector
$w$ fixed about the north axis, if one exists. Otherwise all axial
averages are zero there. Define $w_u=\pi(g)w$ for $ge_3=u$.
This is well defined and polynomial in $u$: in a tensor basis
$e_3,e_1\pm i e_2$ each contributing word has equal numbers of
opposite weights. A rotated opposite pair is $I-uu^\top$ plus
or minus $i$ times the cross-product matrix of $u$. The $w_u$
span the summand by irreducibility.

The sum of squares of the three infinitesimal coordinate rotations
is self-adjoint and commutes with rotations, since conjugation mixes
the generators orthogonally. Its eigenspaces are invariant, hence
it is scalar on the summand. For another north-fixed vector $v$,
horizontal circle averaging makes $\langle v,w_u\rangle$ a
polynomial $h(t)$ of $t=u_3$. The same sum of squares on the
variable $u$ gives $(1-t^2)h''-2th'$. A nonzero eigenpolynomial
of degree $l$ has eigenvalue $-l(l+1)$, and is unique up to scale
by canceling leading terms. For $v=w$ the value at one is one.
Thus if $v\perp w$ its coefficient is identically zero and the
spanning property gives $v=0$. Each nonzero axial projection
therefore has rank one on this summand.

The coefficient normalized at one is
\[
 H_l(t)=\frac1{2\pi}\int_0^{2\pi}
      (t+i\sqrt{1-t^2}\cos\theta)^l\,d\theta.
\]
It is the axial average of the harmonic polynomial $(x_3+i x_1)^l$
on the sphere: expanding the rotation squares gives
$|x|^2\nabla^2-(x\cdot\nabla)^2-x\cdot\nabla$, verifying the
equation. The mutual inner products are $H_l(u\cdot u')$.
Degree zero makes every $w_u$ equal. For $b$ axes with common
off-diagonal value $z$, the nonzero eigenvalues of the average are
the nonzero Gram eigenvalues divided by $b$, namely
$(1+(b-1)z)/b$ and $(1-z)/b$.
At zero the odd values vanish and
$H_{2j}(0)=(-1)^j\binom{2j}j/4^j$ by the constant Fourier term.
The first nonconstant value is $-1/2$, and for $j\ge2$ the
magnitude is at most $3/8$ by successive ratios. This gives $7/12$.
At $t=-1/3$, $H_1=t$ and for $l\ge2$ the integral in modulus is
at most the mean of $t^2+(1-t^2)\cos^2\theta$, equal to $5/9$.
This gives $2/3$. The sector bounds sum by orthogonality.

\subsection{Ordinary fermions and either parity}
On the exterior Fock space of $\C^n$ let $a_j^\dagger$ wedge by
$e_j$, $a_j$ be its adjoint, $\Pi$ be particle parity and
\[
 c_{2j-1}=a_j^\dagger+a_j,\qquad c_{2j}=i(a_j^\dagger-a_j).
\]
The Hermitian Majoranas square to identity, anticommute at distinct
indices and anticommute with $\Pi$. Ordinary Gaussian rays are
occupation rays acted on by products of $\exp(t c_jc_l)$ for real
$t$, $j\ne l$. Conjugation rotates a Majorana pair by angle
$\pm2t$; these rotations generate $\SO(2n)$ by elimination.
Paired Majoranas flip an even number of occupations up to phase,
so there is one orbit per parity. No parity promise is imposed on
the input.

On ordinary tensor copies use the acceptance projector
\begin{equation}\label{eq:majorana}
 P=\ind_{\{0\}}(\Lambda),\qquad
 \Lambda=\sum_{j=1}^{2n}c_j\otimes c_j
   =2\sum_{j=1}^n(a_j^\dagger\otimes a_j+a_j\otimes a_j^\dagger).
\end{equation}
Simultaneous rotations preserve $\Lambda$, which kills occupation
squares. Conversely, for any unit $x$, squaring gives
\[
 \|\Lambda x^{\otimes2}\|^2=2n-\|\Gamma\|_2^2,\qquad
 \Gamma_{jl}=(i/2)\langle x,[c_j,c_l]x\rangle,
\]
since off-diagonal expectations of $c_jc_l$ are imaginary.
An oriented orthogonal change reduces the real skew matrix $\Gamma$
to two-dimensional blocks with signed upper entries $\nu_j$.
Indeed split off planes generated by a positive-eigenvalue vector
of $-\Gamma^2$ and its image by $\Gamma$, then pair the kernel
directions and adjust orientation. In the rotated state
$\nu_j=\langle2a_j^\dagger a_j-I\rangle$. Vanishing of the norm
requires all $|\nu_j|=1$, forcing a joint number eigenvector.

For soundness identify three copies in copy order with the exterior
algebra of $\C^3\otimes\C^n$. The global Majoranas are
$C_{j,a}=\Pi^{\otimes(a-1)}\otimes c_j\otimes I^{\otimes(3-a)}$.
Writing $a_{j,a}$ for global annihilators, differentiation of the
exterior action rotating labels $a<b$ gives
\[
 \sum_j(a_{j,a}^\dagger a_{j,b}-a_{j,b}^\dagger a_{j,a})
 =\tfrac12\sum_j C_{j,a}C_{j,b}
 =-\tfrac12\Pi_a\cdots\Pi_{b-1}\Lambda_{ab}.
\]
The first identity follows by anticommutation; in the second, the
earlier Majorana crosses its own parity once. The string is
invertible, including $\Pi_1\Pi_2$ for slots one and three.
Thus the kernel projections are exactly the ordinary pair placements
of $P$. They are the three orthogonal-axis averages, and $P$
commutes with swap. Equation~\eqref{eq:gradient} gives $c_0=1/8$.

For one target sector multiply $P$ by $\Pi_\pm^{\otimes2}$,
where $\Pi_\pm=(I\pm\Pi)/2$. Each parity anticommutes with
$\Lambda$ and preserves its kernel. If $u=\|\Pi_\pm x\|^2>0$
and $F$ is the sector score of the normalized projection, rejection
is at least $1-u^2+u^2(1-F)/8\ge(1-uF)/8$. At $u=0$ it is one.

\subsection{Displacements and independent parity components}
For the displaced model we act on vacuum with exponentials of
$i c_j$ and $c_j c_l$ with real parameters. Following the extra-mode
idea of Lyu and Bu \cite[Definition~V.1, Theorem~V.1]{LB}, set
\[
 Vx=\ket0\Pi_+x+\ket1\Pi_-x.
\]
This is an isometry onto the even subspace of one more mode.
The enlarged Majoranas are $X\otimes I,Y\otimes I,Z\otimes c_j$
with the usual Pauli matrices. The products $iX\otimes c_j$ and
$I\otimes c_j c_l$ intertwine the generators, since $YZ=iX$.
They generate the rotations fixing the first real axis.

In fact the image of the displaced orbit is the entire even
Gaussian orbit. Complex unitary mode changes act by real rotations,
fix vacuum and act transitively on the real unit sphere identified
with the complex unit sphere. Their exterior action implements
the required Majorana conjugations by linearity of creation.
Implementers with equal conjugations differ by a scalar since their
quotient commutes with all number projections and occupation flips.
For a rotation $R$ choose such a mode change $U$ with
$Ue_1=R^{-1}e_1$. Then $RU$ fixes $e_1$ and gives the same vacuum
ray as $R$. Pulling the even pilot back along $V^{\otimes2}$ now
preserves the squared overlaps. All three fermionic models thus
have two-copy linear pilots, proving the rates in
Table~\ref{tab:bounds}.

One may instead allow normalized sums of independently chosen
Gaussian components of opposite parity. With sector weights $p_\pm$
and corresponding normalized infidelities $d_\pm$ (zero for missing
sectors), the infidelity is $\sum p_\pm d_\pm$ by optimizing the two
coefficients. Test equal parities only, accepting unlike outcomes.
Rejection is at least
$\sum p_\pm^2d_\pm/8\ge(\sum p_\pm d_\pm)^2/16$.
The power-law bound gives $O(\Delta^{-4})$ copies.
This larger model contains the displaced orbit: projecting the
extra-mode identity \eqref{eq:majorana} on equal ancilla occupations
kills $X\otimes X+Y\otimes Y$ in those output rows, leaving the
ordinary identity for each unnormalized component. Containment is
strict: $(\ket{000}+\ket{111})/\sqrt2$ has Gaussian components but
its image has only vacuum and full occupation and violates the
pairing identity in Section~\ref{sec:gates}.

\section{Bosonic Gaussian pilots without a cutoff}\label{sec:bosons}

On $L^2(\R^d)$ for arbitrary finite $d\ge1$ let $\G$ consist of the
normalized functions
\[
 C\exp(-x^\top A x/2+b^\top x),\qquad
 A=A^\top,\quad \Re A>0,\quad b\in\C^d .
\]
Centered rays have $b=0$ and coherent rays have $A=I$. We use a
balanced splitter $B$ with outputs $(x+y,x-y)/\sqrt2$, called sum
and difference. The reduced state of the difference in
$\Xi=B\psi^{\otimes2}$ is $\rho_-$.

\subsection{Coordinates}
Use the holomorphic transform
\[
 f(z)=\pi^{-d/4}\int_{\R^d}
 e^{-|x|^2/2+\sqrt2 z^\top x-z^\top z/2}\psi(x)\,dx .
\]
The normalized monomials $z^\nu/\sqrt{\nu!}$ correspond to an
orthonormal basis. Kernel inner products are $e^{\bar z^\top w}$
by Gaussian integration, and Fourier uniqueness at imaginary $z$
gives completeness. Differentiation on compact parameter sets
follows from Gaussian domination and Cauchy--Schwarz. Orthogonal
changes of copy coordinates give the same variable substitutions.
Homogeneous sectors are symmetric tensor powers; we keep their
full Hilbert sum.

The Gaussian integral takes our rays to exponentials
$C'\exp(z^\top Zz/2+l^\top z)$, $Z=Z^\top$. Conversely the
positive-sign Fourier transform of $e^{-|x|^2/2}\psi(x)$ for such
an exponential is proportional to
$\exp(-y^\top(I+Z)y/4+i l^\top y/\sqrt2)$, by $z=iy/\sqrt2$.
Square integrability forces $\Re(I+Z)>0$ by integration along
its real eigenvectors. Fourier inversion gives
$A=2(I+Z)^{-1}-I$, $b=\sqrt2(I+Z)^{-1}l$; square integrability
of $\psi$ forces $\Re A>0$. The complex Gaussian integral here
follows by real whitening, diagonalizing the imaginary part and
continuing the one-variable formula in the positive-real-part
half-plane. In particular two centered Gaussians are never
orthogonal. Centering means $l=0$, and coherence means $Z=0$.

\subsection{Two-copy projections}
Let $P_0$ average all rotations of two copy coordinates. This
orthogonal projection commutes with swap. Its fixed pure squares
are precisely centered Gaussian squares. Invariance at angle
$\pi/4$ gives
$f(z)f(0)=f(z/\sqrt2)f(-z/\sqrt2)$, so $f(0)\ne0$ since the
right side cannot vanish identically. In a local logarithm of
$f/f(0)$ only degree two survives: the factor
$(1+(-1)^j)2^{-j/2}$ equals one only at $j=2$ among positive
degrees. Analytic continuation proves the assertion, and the
converse follows by substitution. The three placements are the
three orthogonal-axis projections on copy labels. By
\eqref{eq:gradient} rejection is at least $1/8$ times infidelity.

For coherent rays take $Q=B^*(I\otimes\ket0\bra0)B$, with $\ket0$
the vacuum. Swap commutes with $Q$ since vacuum is even. Fixed
squares satisfy $f(z)f(w)=h((z+w)/\sqrt2)$. Setting one variable
to zero gives $f(0)\ne0$ and $f(z)f(w)=f(0)f(z+w)$. The local
logarithm is additive, hence linear, and the converse is immediate.
On three copies split the labels into the uniform line and its
perpendicular plane. Group monomials by plane degree $j$.
Each placement forces all plane labels along the appropriate
permutation of $(1,1,-2)/\sqrt6$. The physical mode labels form
a free symmetric tensor, and the uniform-line factor is free.
The cross Gram operators are $(-1/2)^j I$. Degree zero passes;
for $j\ge1$ the two Gram eigenvalues divided by three are at most
$1/2$. Thus \eqref{eq:gradient} gives coefficient $1/4$.

\subsection{Rotation of two differences}
Apply $P_0$ to the differences only on two copies of $\Xi$. The
three-placement spectrum on joint vectors is unchanged because the
operator is identity on the sums. A perfectly accepted joint square
has a pure centered Gaussian difference. Indeed every positive-weight
eigenvector of the difference marginal must have a fixed square,
by positivity. Two centered Gaussians cannot be orthogonal, so the
marginal has rank one and the joint vector factors. Optimizing the
sum factor and applying \eqref{eq:gradient} gives
\[
 R_4:=1-\Tr P_0\rho_-^{\otimes2}
 \ge\tfrac18\left(1-\sup_{\gamma\ {\rm centered}}
                         \langle\gamma,\rho_-\gamma\rangle\right).
\]
For each such $\gamma$, a real invertible change of coordinates
with its unitary Jacobian factor and a quadratic phase send it to
vacuum. This unitary $U$ preserves $\G$ in both directions and
$U^{\otimes2}$ commutes with $B$ by preservation of the sum of
quadratic forms. The deficit for $\gamma$ is the coherent-test
rejection of $U\psi$, at least $(1-F_{\G}(\psi))/4$. Hence
\begin{equation}\label{eq:rotation}
 R_4\ge(1-F_{\G}(\psi))/32.
\end{equation}

\subsection{Three copies for the full family}
Average rotations of three copies fixing $(1,1,1)/\sqrt3$.
They preserve the sum and the total quadratic form, so all Gaussian
cubes pass. On four copies take the mean $T_4$ of the four placements.
In the complement of $u=(1,1,1,1)/2$ their axes are
$2(e_i-u/2)/\sqrt3$, with pairwise inner products $-1/3$.
Let $P_{\rm all}$ project onto rotation invariants of $u^\perp$,
and $P_{\rm diff}$ average rotations in the plane of
$(e_1-e_2)/\sqrt2,(e_3-e_4)/\sqrt2$. The tetrahedral estimate gives
\[
 I-T_4\ge (I-P_{\rm all})/3\ge (I-P_{\rm diff})/3.
\]
On identical inputs this is $R_3\ge R_4/3$, proving a three-copy
pilot of constant $1/96$ by \eqref{eq:rotation}. The two- and
three-copy results prove the bosonic rows of Table~\ref{tab:bounds}.
No step differentiates an input of unbounded energy.

Two copies would not suffice for a perfectly complete pilot for
the full family. In sum and difference variables $u,v$, unnormalized
Gaussian squares are
$\exp(-(u^\top A u+v^\top A v)/2+\sqrt2 b^\top u)$.
Differentiating at $A=I,b=0$ gives norm limits of linear combinations
of squares, by Gaussian domination. They span the vacuum times the
polynomial algebra generated by $u_i$ and $u_i u_j+v_i v_j$.
This contains every polynomial even under $v\mapsto-v$.
Hermite completeness and even symmetrization give the entire
symmetric square, which any perfectly complete rejection must kill.

\subsection{Comparison with earlier tests}
Yaghubi Rad et al.\ \cite[Theorem~F.12, Proposition~F.13]{Rad}
prove the two-copy obstruction and stronger pure constants:
$R_4\ge3(1-F_{\G})/32$ and $R_3\ge(1-F_{\G})/24$.
Bri\"et et al.\ \cite[Theorem~6.7]{BCWW} obtain $1/48$ for a
four-copy rotation test; Iyer et al.\ \cite[Theorem~6.1, (6.66)]{Iyer}
obtain $2/135$ for three copies. These are rotation tests.
The next section controls the single SWAP on the difference outputs.

For mixed inputs, Girardi et al.\ \cite[Theorems~3, 7, 8]{Girardi}
treat energy-dependent testing and distinguish pure from mixed
Gaussian targets. Dai, Paris and Zhang \cite{DPZ} study multicopy
interference and a hierarchy with finite-mean completeness.
Agnostic learning by Arulandu et al.\ \cite[Theorem~4.19]{Arulandu}
also yields tolerant testing by checking the learned ray on fresh
copies. Their formal bound depends on modes and on an energy bound
$E_0\ge3$ for a closest Gaussian, of the form
$(d+1)^{\operatorname{poly}(1/\epsilon)}
\operatorname{poly}(\log(1/\delta),1+\log\log E_0)$
at accuracy $\epsilon$ and failure probability $\delta$.
The present decision bound is uniform in both resources.

\section{An explicit comparison for optical SWAP}\label{sec:optics}

\begin{theorem}[Difference-output purity]\label{th:optical}
For every unit $\psi\in L^2(\R^d)$, $1\le d<\infty$, the balanced
splitter satisfies
\begin{equation}\label{eq:optical}
 1-\Tr\rho_-^2\ge\frac{3}{36608}(1-F_{\G}(\psi))
                    \ge\frac{1-F_{\G}(\psi)}{12288}.
\end{equation}
Every Gaussian input gives zero defect.
\end{theorem}

The four-copy purity experiment appears in Bu and Li
\cite[Figure~1, Theorem~2]{BuLi} and Hahn and Takagi
\cite[Figure~3]{HT}. The comparison needed here goes from high
purity to small rotation rejection. We first establish a gap on
eight real labels, then realize the relevant motions on sixteen
original labels. The extra copies enter only in the proof.

\subsection{A finite incidence certificate}
Our choice of matrices is motivated by the dyadic geometry in
Kantor \cite{Kantor} and Kirschmer and Nebe \cite{KN}.
Number the labels $0,\ldots,7$, let $L_i$ negate coordinate $i$,
and use row $i$ equal to $e_{\pi(i)}^\top$ for permutations.
Write $H_v=I-2vv^\top/(v^\top v)$, and in a four-label block put
\[
 H=H_{(1,1,1,1)},\quad J=H_{(-1,1,1,1)},\quad
 T=(01),\qquad P=(123).
\]
Let $B_0$ be generated by
\[
 L_0L_1,\ L_0L_2,\ L_0L_3,\ (01)(23),\ (02)(13),\
 L_0L_4,\ T\oplus T,\ (04)(15)(26)(37).
\]
Define $K_i=\langle B_0,g_i\rangle$ separately for the five entries
\[
 (g_0,\ldots,g_4)=
 ((24)(35),\,P\oplus P,\,P\oplus P^\top,\,H\oplus H,\,H\oplus J).
\]
The order of $B_0$ is $8192$ and $[K_i:B_0]=3$ for each $i$.
In $G_{ij}=\langle K_i,K_j\rangle$, each flag $xB_0$ has two
endpoints $xK_i,xK_j$. Let $N$ count flags between the endpoints
and let $\mathcal J$ denote the all-ones matrix. The complete list
of incidence products is
\[
\begin{array}{c|r|r|c|c}
 i<j & \#\text{pairs} & \#\text{flags} & \text{endpoint counts}
        & NN^\top\\ \hline
 i=0 &4&21&7,\ 7&2I+\mathcal J\\
 i>0 &6&9&3,\ 3&3\mathcal J
\end{array}
\]

Here is the enumeration, implemented in
\texttt{verify\_certificates.py}. For each set of zero, one or two
adjoined generators start with the identity. Given a new matrix
$x$, form one flag by closing $x$ under right multiplication by
the eight base generators, inserting unseen matrices until the list
is exhausted. Record its size and label each element by its flag.
For each flag, including newly created flags, right multiply every
one of its elements by each adjoined $g_i$. Form a new flag if
the result is unlabeled; record the link to the resulting flag
with color $i$. A connected component using color $i$ alone is one
endpoint $xK_i$. For each flag increment the entry of $N$ indexed
by its two component labels, then multiply by the transpose. For
instance the four pairs with $i=0$ each enumerate $172032$ matrices.

For exact storage first close the rows $8e_j^\top$ under the same
right moves. Each generator is stored doubled, so each step uses
integer matrix multiplication and an exact division by two.
A matrix is a tuple of eight row indices. All the lists are closed
and finite. Since each generator acts injectively, closure also
gives inverses; this certifies the groups without a word-length cutoff.

\begin{lemma}[Five averages]\label{lem:gap}
In any unitary representation $\pi$ of the generated group let
$P_i$ average over $K_i$, $Q_i=I-P_i$, and $P_*$ project onto the
common fixed space. Then
\begin{equation}\label{eq:gap}
 \tfrac{2}{35}\|(I-P_*)y\|^2\le\sum_{i=0}^4\|Q_i y\|^2 .
\end{equation}
\end{lemma}
\begin{proof}
On each pair group embed $y$ isometrically as the vector-valued
function $x\mapsto\pi(x)y$ with uniform probability. This
intertwines $\pi(g)$ with right translation $f(x)\mapsto f(xg)$.
The fixed functions are constant on $xK_i$ or $xK_j$, respectively,
and the common functions are constant by generation. In normalized
indicator bases the cross Gram matrix is $N/3$. Off the common
space the cosines are bounded by $\kappa_{0j}=\sqrt2/3$ and
$\kappa_{ij}=0$ for $0<i<j$.

The same bounds hold for the complements after removing their
common space. Indeed singular value decomposition of the two finite
scalar bases splits the pair into common directions, orthogonal
directions and two-planes with lines of a given cosine. Perpendicular
lines have the same absolute cosine. Apply this by components for
vector-valued functions. The common component of $Q_i y,Q_j y$
contributes a nonnegative squared norm. Therefore
$\Re\langle Q_i y,Q_j y\rangle\ge-\kappa_{ij}\|Q_i y\|\|Q_j y\|$.
With $D=\sum_i Q_i$, $a=\|Q_0y\|$ and
$b^2=\sum_{j>0}\|Q_jy\|^2$, this gives
\[
 \|Dy\|^2\ge a^2+b^2-\tfrac{4\sqrt2}{3}ab
 \ge(1-2\sqrt2/3)\langle y,Dy\rangle
 \ge\tfrac{2}{35}\langle y,Dy\rangle,
\]
since $8\cdot35^2<9\cdot33^2$. The spectral theorem and
$\ker D=\operatorname{ran}P_*$ prove \eqref{eq:gap}.
\end{proof}

\subsection{Which rotations must fix a common vector?}
Closing the four unsigned permutation generators of the base list
together with $g_0,g_1,g_2$ gives $20160=8!/2$ even permutations
by the same enumeration. Thus all even permutations occur and,
by conjugating double flips, so do all even sign changes.
For $L$ the first sign in a four-block, $LHL=HLH=J$, whence
$L_0L_4g_4g_3=L\oplus J$. We can therefore place one sign on a
spare index and a four-position reflection with arbitrary signs
on disjoint indices: unused positions correct either parity.

Keep the sign index fixed and multiply two such elements whose
reflection supports share three entries, with matching signs
there. The sign cancels. The unit normals have inner product $3/4$,
so the product rotates their plane by $2\theta$ with
$\cos\theta=3/4$. If $\theta/\pi$ were rational,
$2\cos\theta=3/2$ would be a rational algebraic integer, hence an
integer. The powers thus have dense angles by the pigeonhole
principle.

On any finite tensor sector a common fixed vector is killed by the
derivative of this circle action and all its sign and permutation
conjugates. The skew generator is proportional to the wedge of
the normals. Averaging its conjugates by even signs against
$\epsilon_i\epsilon_j$ isolates its $ij$ component: the characters
are distinct because the symmetric difference of different pairs
is neither empty nor the full eight-set. At least one component
is nonzero; even permutations give every coordinate plane.
The derivative acts linearly in the generator by the product rule.
Exponentiation now gives invariance under every coordinate rotation.
The inclusion holds on the full Hilbert sum by applying it sector
by sector.

\subsection{From four physical copies to eight difference labels}
\begin{proof}[Proof of Theorem~\ref{th:optical}]
Write $r=(1-\Tr\rho_-^2)/2$. Swapping two difference outputs
has expectation $\Tr\rho_-^2$ by the marginal eigenbasis expansion.
Conjugating back gives $H_{(1,-1,-1,1)}$ on the original labels.
On $x=\psi^{\otimes16}$ any reflection with two plus and two minus
signs on any four positions thus has squared displacement $4r$.

Let $d_i=(e_{2i}-e_{2i+1})/\sqrt2$, $0\le i<8$.
We act on the eight differences alone, fixing the sums. A permutation
of differences alone need not fix $x$. Instead take a unit top
eigenvector $\eta$ of $\rho_-$ with eigenvalue $\lambda>0$.
Interchanging the two original inputs fixes $\Xi$ and negates
the difference coordinate. Thus $\rho_-$ is supported on the
even subspace for total parity and $\eta$ is even.
The vector $y=\eta^{\otimes8}$ is fixed by signed permutations, and
\[
 \rho_-^{\otimes8}\ge\lambda^8 yy^*,\qquad
 1-\lambda^8\le8(1-\lambda)\le8(1-\Tr\rho_-^2)=16r.
\]
For an operation $U$ on differences alone, measuring
$(U-I)^*(U-I)$ proves that the squared displacement on $y$ times
$\lambda^8$ is at most that on $x$.

In the sixteen-dimensional label space put
\[
 h=H_{(1,1,-1,-1)},\qquad S=h\oplus h\oplus I_8,\qquad T=(04).
\]
The involutions on the two four-sets commute, so simultaneous
diagonalization bounds the squared displacement of $S$ by $8r$.
Since $T$ fixes $x$, the displacement norm of $STS$ is at most
twice that of $S$, using $(T-I)Sx=(T-I)(S-I)x$ in the induced
action. Its normal satisfies
\[
 2S(e_0-e_4)=(1,-1,1,1,-1,1,-1,-1,0,\ldots,0)^\top.
\]
An original permutation $P$ can send this vector to any
$w=\sum_{i\in J}\epsilon_i(e_{2i}-e_{2i+1})$, $|J|=4$.
Then $4PSTSP^\top=4I-ww^\top$. In particular each reflection
normal to $\sum_{i\in J}\epsilon_i d_i$ fixes the sums and has
squared displacement at most $32r$ on $x$. The certificate checks
all $\binom84 2^4=1120$ conjugations, including the sum and cross
blocks of the full $16$ by $16$ matrices.

Both $g_3,g_4$ are products of two commuting such reflections, so
$\lambda^8\|(\pi(g_i)-I)y\|^2\le64r$ for $i=3,4$.
The other three $Q_i$ vanish on $y$. For $i=3,4$ the nonidentity
cosets of $B_0$ in $K_i$ both have representatives $b g_i$ with
$b\in B_0$. Otherwise $g_i$ would normalize $B_0$ and, being an
involution, give index at most two. Since $B_0$ fixes $y$,
\[
 \|Q_i y\|^2=\frac{1}{2|K_i|}
       \sum_{u\in K_i}\|(\pi(u)-I)y\|^2
       =\frac13\|(\pi(g_i)-I)y\|^2.
\]
It follows that $\lambda^8\sum_i\|Q_i y\|^2\le128r/3$.
The rotation projection on the first two differences contains the
common fixed space. Its rejection on $\rho_-^{\otimes8}$ is $R_4$.
Apply \eqref{eq:gap} to $y$ and charge the remaining positive part
its trace. By \eqref{eq:rotation},
\[
 \frac{1-F_{\G}(\psi)}{32}\le R_4
 \le\left(\frac{35}{2}\cdot\frac{128}{3}+16\right)r
 =\frac{2288}{3}r\le768r .
\]
Since the purity defect is $2r$, this proves \eqref{eq:optical}.
For Gaussian inputs the wave function factors in sum and difference.
\end{proof}

\begin{corollary}[Using the stronger rotation estimate]
Assuming the rotation bound of Yaghubi Rad et al.\
\cite[Theorem~F.12, (F.79)]{Rad}, the coefficient in
\eqref{eq:optical} can be replaced by $9/36608>1/4096$.
\end{corollary}
\begin{proof}
Use $R_4\ge3(1-F_{\G}(\psi))/32$ in the last display.
\end{proof}

\subsection{The reverse inequality}
\begin{example}[Counterexample to the quantitative lower bound on purity]
The one-mode vector $(\sqrt{24}\ket0+\ket4)/5$ refutes
$\Tr\rho_-^2\ge F_{\G}(\psi)^2$ in Bu and Li
\cite[Theorem~2]{BuLi}, version~1. Its unnormalized holomorphic
polynomial $1+z^4/24$ has squared norm $25/24$. The joint output is
\[
 1+\frac{u^4+6u^2v^2+v^4}{48}
     +\frac{(u^2-v^2)^4}{16\cdot24^2}.
\]
Let $A_{ij}$ be the coefficient of $u^{2i}v^{2j}$ and
$W=\operatorname{diag}(0!,2!,4!,6!,8!)$. The partial trace with
the factorial weights gives
\[
 \Tr\rho_-^2=
 \frac{\Tr[(W^{1/2}AWA^\top W^{1/2})^2]}{(25/24)^4}
 =\frac{2849559803}{3200000000}
 <\frac{576}{625}\le F_{\G}(\psi)^2.
\]
Vacuum witnesses the last inequality. Both marginals have the same
purity since the joint state is pure. The exact Gaussian zero set
agrees with Theorem~\ref{th:optical}.
\end{example}

The role of the vacuum is one-sided. For the normalized polynomial
proportional to $32+\sqrt2 z$, direct factorial contraction gives
\[
 F_{\vac}=\frac{512}{513},\quad
 \Tr\rho_-^2=\frac{46171947691}{46171948374},\quad
 R_4=\frac{911}{123125195664}<\frac{1-F_{\vac}}{32}.
\]
For instance, to compute $R_4$, project the two difference variables
in degree $2j$ onto $(z^2+w^2)^j$, of squared norm $4^j(j!)^2$;
the invariant line follows by using the opposite circle weights
$z\pm iw$. Thus replacing $F_{\G}$ by vacuum overlap in
\eqref{eq:rotation} would strengthen it to a false assertion.

\section{Schmidt rank and open-chain bond dimension}\label{sec:rank}

For a chain $\HH_1\otimes\cdots\otimes\HH_k$ of arbitrary finite
local dimensions, write $\mps(\chi)$ for the rays with all prefix
Schmidt ranks at most $\chi$. This is equivalent to the usual matrix
product parametrization with scalar boundary indices: expand each
left Schmidt basis inside the previous left support tensored with
the next site. Conversely contracting the factors on either side
of a cut gives at most $\chi$ products. At $k=2$ the model is
exactly bipartite Schmidt rank at most $\chi$.

\begin{theorem}\label{th:mps}
For arbitrary mixed input, $k\ge2$, integer $\chi\ge1$ and
$0\le g<f\le1$, the following numbers of copies suffice:
\[
 \begin{array}{ll}
 \mps(\chi): & O(k^2\chi^2\Delta^{-4}\log(2k\chi/\Delta)),\\
 \text{Schmidt rank at most }\chi:
       & O(\chi^2\Delta^{-4}\log(2\chi/\Delta)).
 \end{array}
\]
The constants are absolute. For $\chi=1$ the product bound in
Table~\ref{tab:bounds} is independent of $k$.
\end{theorem}

Cedillo Vayson de Pradenne and Cotler
\cite[Theorem~C.14, Corollary~C.15]{CC} give proper agnostic
learning and tolerant testing on mixed inputs with a polynomial
dependence that includes physical dimension. Unequal dimensions
may be padded: local projection back preserves rank bounds. For
pure bipartite inputs the leading $\chi$ eigenvalues of the left
marginal sum to the optimum, so O'Donnell and Wright
\cite[Theorem~1.7, Corollary~1.8]{OWT} already give
$O(\chi^2/\Delta^2)$ copies. Indeed a left projection of rank
$\chi$ retains at most this sum by its diagonal entries in the
eigenbasis; the leading support attains it after normalization.
For mixed inputs the left spectrum is insufficient: a Bell pair
and its dephased mixture have identical marginals but scores $1$
and $1/2$ at $\chi=2$.

Why not apply a linear pilot? For $\chi\ge2$ consider
\[
 x_u=\sqrt{1-\chi u}\ket{00}+\sqrt u\sum_{i=1}^\chi\ket{ii},
 \qquad 0<u<1/(\chi+1).
\]
The discarded mass is $u$. In any fixed power $x_u^{\otimes m}$
group terms by the multiset of labels. Every component using at
most $\chi$ labels is in the span of rank-$\chi$ powers, by
extracting its coefficient in $(\sum z_i\ket{ii})^{\otimes m}$
on that label set by interpolation. Perfect completeness kills
those components. The rest have total squared norm at most
$\binom m\chi(\chi u)^\chi=o(u)$ by counting nonzero draws.
Padding with product sites preserves this obstruction. We therefore
estimate the entire growing power span.

\subsection{The inverse of a sum of transpositions}
\begin{lemma}[Rank witness]\label{lem:rank}
Let $\omega$ be supported on the span of $s$th powers of vectors
of Schmidt rank at most $b$ on $A\otimes B$ and $\sigma=\omega_1$.
For any vector $w$, with largest squared Schmidt coefficient
$p_{\max}(w)$ without normalization,
\begin{equation}\label{eq:witness}
 \langle w,\sigma w\rangle
 \le b(1-1/s)p_{\max}(w)+(b^2/s)\|w\|^2 .
\end{equation}
\end{lemma}
\begin{proof}
Adjoin a color space $C=\C^b$ and let $\Pi_s$ symmetrize the
$s$ pairs in $A\otimes C$. Trace out the colors:
\[
 \mathcal D_s=\Tr_{C^{\otimes s}}\Pi_s
   =\frac1{s!}\sum_{\pi}b^{\#\mathrm{cycles}(\pi)}U_\pi,\qquad
 P_s=\supp\mathcal D_s ,
\]
where $U_\pi$ permutes the left slots and support denotes its
projection. Each cycle contributes one free color. The sum is
central, so $P_s$ commutes with every permutation. Every rank-$b$
or lower vector comes from $A\otimes C$ by a linear map $C\to B$
on the second factor. Its power therefore lies in $P_s\otimes I$:
the kernel of the partial trace tensored with the color space is
killed by $\Pi_s$, by positivity.

Put $K_j=bI+\sum_{i\ne j}U_{(ij)}$, using hats for omitted slots
and identities on missing left factors. Inserting slot $j$ into
a permutation gives
\[
 s\mathcal D_s=K_j\mathcal D_{\hat j},\qquad
 s\Tr_{C_j}\Pi_s=(K_j\otimes I)\Pi_{\hat j}.
\]
Indeed factor $s\Pi_s$ as
$(I+\sum_{i\ne j}U_{(ij)}\otimes U^C_{(ij)})\Pi_{\hat j}$
and trace the color at $j$. Each color swap gives identity.
Take $\mathcal D_0=1$. The factors commute since $K_j$ is invariant
under permutations fixing $j$. Thus $P_s\le P_{\hat j}$ and
$K_j$ is positive semidefinite on $P_{\hat j}$, strictly positive
on $P_s$. Let $L_j$ be its inverse on $P_s$, zero elsewhere.
We claim
\begin{equation}\label{eq:inverse}
 \frac1s\sum_j L_j\le\frac bs P_s .
\end{equation}
Let $E$ be a nonzero spectral projection for one eigenvalue of the
left side within $P_s$. It commutes with all permutations by
covariance of $L_j$, hence with the joint symmetrizers as well.
The rank of $(E\otimes I)\Pi_{\hat j}$ with color $j$ omitted
equals that of $\Tr_{C_j}[(E\otimes I)\Pi_s]$ by invertibility
of $K_j$ on $E$. A partial trace over dimension $b$ increases
rank by at most a factor $b$, being a sum of $b$ compressions.
Both untraced products are projections, so
\[
 s\Tr E L_j\mathcal D_s=\Tr E\mathcal D_{\hat j}
 \le b\Tr E\mathcal D_s .
\]
Average over $j$ and divide by $\Tr E\mathcal D_s>0$ to prove
\eqref{eq:inverse}.

Let $T_j$ contract the $j$th pair with $w$. For a unit vector
$\Psi$ in the allowed span, with right identities implicit,
factor $\Psi=(P_s K_j P_s)^{1/2}L_j^{1/2}\Psi$. Then
\[
 \|T_j\Psi\|^2\le
 \|T_j P_s K_j P_s T_j^*\|_\infty\langle\Psi,L_j\Psi\rangle.
\]
By positivity on the smaller-slot support,
$P_sK_jP_s\le P_{\hat j}K_jP_{\hat j}$. The latter projections
act only on other slots and pass through the contraction.
Contracting $K_j$ gives
$b\|w\|^2 I+\sum_{i\ne j}(\Tr_B ww^*)_i$, of norm at most
$b\|w\|^2+(s-1)p_{\max}(w)$. Average using \eqref{eq:inverse}
and extend by linearity to mixtures. The support restriction is
essential: at $b=1,s=3$ the alternating representation has
$K_j$ eigenvalue $-1$.
\end{proof}

\subsection{Weighting a spectrum}
For paired Schmidt coordinates $(e_i,f_i)$ on a list of size $D$
and $x_i\ge0$, write $w=\sum_i x_i e_i\otimes f_i$,
$X_A=\sum_i x_i e_i e_i^*$ and $X_B=\sum_i x_i f_i f_i^*$.
Then
\[
 \langle w,\sigma w\rangle\le
 b\Tr[(X_A\otimes X_B)\sigma]+b^2D\max_i x_i^2/s .
\]
To see this, scale to $\max x_i=1$ unless all vanish. Apply the
success contraction $W=\sqrt{X_A}\otimes\sqrt{X_B}$ on every
slot. For each pattern with $l>0$ successes the retained state
lies in the corresponding rank span: on generators, slicing
failures leaves a scalar times $(Wz)^{\otimes l}$ and the product
filter preserves the rank cap. Apply \eqref{eq:witness} on each
success with $\sum_i e_i\otimes f_i$. The sum is at most
$bl+b^2D$, also bounding the zero-success case. Its expectation
is $s\langle w,\sigma w\rangle$, and $\E l=s\Tr W^*W\sigma$.
Only the marginal success probabilities are needed.

\begin{lemma}[Tail of a leading vector]\label{lem:tail}
Let $(\alpha,q)$ be any top eigenpair of $\sigma$, put
$R=\sigma-\alpha qq^*$, $\beta=\|R\|_2$, and let $p_i$ be the
decreasing squared Schmidt coefficients of $q$.
With $\ell_s=1+\lceil\log_2(2s)\rceil$,
\begin{equation}\label{eq:tail}
 \alpha\sum_{i>b}p_i\le
 C\left(b\sqrt{\ell_s}\,\beta+b^2\ell_s/s\right).
\end{equation}
\end{lemma}
\begin{proof}
First take the nonzero entries through index $2b$, say $D$ of
them. If $D>b$ set $p=p_b$, $x_i=1/\sqrt{p_i}$ on the first
$b$ entries and $x_i=\sqrt{p_i}/p$ on the rest of this list.
For $\theta=\sum_{b<i\le D}p_i$ and $U=b+\theta/p$ we have
\[
 \langle w,q\rangle=U,\quad \sum x_i^2p_i\le U,\quad
 \sum x_i^2\le U/p,\quad \max x_i^2\le1/p .
\]
Since $\|X_A\otimes X_B\|_2=\sum x_i^2$, the weighted inequality
gives $\alpha U^2\le b\alpha U+b\beta U/p+b^2D/(sp)$.
Hence $\alpha\theta\le b\beta+2b^2/s$. This is trivial for
$D\le b$ and also bounds $\alpha b p_{2b+1}$, padding by zeros.

Beyond index $2b$ bin entries larger than $1/s^2$ by
$2^{-j-1}<p_i\le p'=2^{-j}$. For a nonempty bin of size $D'$
and mass $\theta'$ take $w$ equal to the normalized part of $q$
on the bin. Now $\sum x_i^2=1$, $D'\max x_i^2\le2$. Compress $R$
to the product of the bin's two coordinate spaces and call the
resulting norm $\beta_j$. The weighted inequality gives
$\alpha\theta'\le b\alpha p'+b\beta_j+2b^2/s$.
The upper endpoints sum to at most $4p_{2b+1}$, and
$\sum_j\beta_j^2\le\beta^2$ by disjointness. There are at most
$2\ell_s$ bins, so Cauchy--Schwarz suffices. Finally, if the
residual with $p_i\le1/s^2$ has positive mass $z$, apply
\eqref{eq:witness} to its normalized vector. Then
$\alpha z\le b/(s^2z)+b^2/s$, implying
$\alpha z\le\sqrt b/s+b^2/s$ by the quadratic inequality.
\end{proof}

\subsection{All cuts of one vector}
\begin{proof}[Proof of Theorem~\ref{th:mps}]
Take a finite purification and place its reference last, as site
$k+1$. All generators of $V_s$ have rank cap $\chi$ on the
$k-1$ original cuts and cap one on the last cut. After conditioning
one pair on $v$ at $h>0$, these support constraints still hold on
$s-1$ pairs. For the marginal $\xi$ of \eqref{eq:occ},
\[
 \|P\xi\|_2\le D_2/h,\qquad
 \alpha=\|\xi\|_\infty\ge t-1/(s-1).
\]
Indeed contracting the second output of
$(P\otimes I)\omega_2(\ket v\otimes I)$ with $\bra v$ gives
$hP\xi$ by symmetry of the two inputs. The other bound follows from
\eqref{eq:occ}. For any one top eigenvector $q$,
$\|\xi-\alpha qq^*\|_2\le\|P\xi\|_2$ since $\|\xi u\|\le\alpha$,
and $\alpha\sqrt{1-|\langle q,u\rangle|^2}\le\|P\xi\|_2$.

Apply Lemma~\ref{lem:tail} on every cut of this same $q$.
The infidelity of $q$ to $T$ is at most the sum of its discarded
Schmidt masses. Indeed, proceed from the left, projecting the
current vector onto the best allowed left support inside the
previous support tensored with the new site. The projections,
extended by identities, are nested and the squared losses add.
At each cut the previous projection acts by a left contraction on
the original matrix. Applying it to the original best truncation
gives an admissible competitor with squared error at most the
original tail. The last cut factors off the reference. Normalizing
the result gives squared overlap equal to the retained squared norm;
if it vanishes the bound is trivial.

For unit vectors the distance of their projectors in operator norm
equals the square root of infidelity, by restriction to their span.
Its triangle inequality, the bounds on $\alpha$ and $q$, and
$d_u\le1$ give
\[
 t d_u^2\lesssim k\bigl(\chi\sqrt{\ell_s}\,D_2/h+\chi^2\ell_s/s\bigr).
\]
Multiply by $h$ and use $d_u\ge(\sqrt{h/t}-\sqrt g)_+$ to get
\[
 (h-\sqrt g\,a)_+^2\lesssim
 k\bigl(\chi\sqrt{\ell_s}\,D_2+h\chi^2\ell_s/s\bigr).
\]
This also holds on zero histories.

Run $\lfloor n/2\rfloor$ steps of Lemma~\ref{lem:gain} with $j=2$.
In the notation of Proposition~\ref{prop:iterate},
$\E D_2\lesssim H^{1/4}\sqrt{A_{i+1}-A_i}$ by Cauchy--Schwarz.
Hence
\[
 z_i^2\lesssim k\left(\chi\sqrt{\ell_n}H^{1/4}
 \sqrt{A_{i+1}-A_i}+H\chi^2\ell_n/n\right).
\]
Either $\delta\lesssim(k\chi^2\ell_n/n)^{1/2}$ or the last term
accounts for at most half of $z_i^2$ throughout, since
$z_i\ge\delta/2$. Then
$A_{i+1}-A_i\gtrsim z_i^4/(k^2\chi^2\ell_n\sqrt H)$.
For $g<H/2$ sum using the budget $\sqrt H$ and $\delta>H/2$.
Otherwise sum the increases of $z_i^{-3}$, at least
$3\sqrt g(A_{i+1}-A_i)/z_i^4$, ending at most at $8/\delta^3$.
Together these give
\[
 H_n\le g+C\left((k^2\chi^2\ell_n/n)^{1/3}
                       +(k\chi^2\ell_n/n)^{1/2}\right).
\]
Taking $m$ of order $k^2\chi^2\Delta^{-3}\log(2k\chi/\Delta)$
with a sufficiently large absolute constant gives
$\ell_m=O(\log(2k\chi/\Delta))$ and makes the average error at
most $\Delta/4$. Lemma~\ref{lem:subset} proves both assertions.
\end{proof}

\section{Computational cost for fermionic testing}\label{sec:gates}

\begin{theorem}\label{th:gates}
For ordinary fermionic Gaussian rays, either fixed sector, the
displaced orbit, or independently chosen parity components, there
are uniform circuits polynomial in the number of modes and threshold
bit lengths at each fixed gap. A uniform algorithm polynomial also
in the inverse gap for any of these models would imply
$\mathrm{NP}\subseteq\mathrm{BQP}$.
\end{theorem}

\subsection{A graph objective allowing arbitrary pairing}
Paul, Zhao and Dai \cite[Theorem~4, Appendix~A]{PZD} embed positive
product objectives in mixed two-fermion Slater optimization using
opposite spins. Arulandu et al.\ \cite[Fact~6.1, Theorem~6.2]{Arulandu}
use a clique reduction for bosons. We add a reward for total
two-particle weight to control Gaussian competitors outside the
Slater manifold.

For a simple graph $G$ on $d$ vertices split $2d$ modes into
orthogonal copies $A,B$ of $\C^d$, with bases $a_i,b_i$ in that
order. Let $T$ project onto the orthonormal edge vectors
$h_{ij}=(a_i\wedge b_j+a_j\wedge b_i)/\sqrt2$ for
$\{i,j\}\in E(G)$. With $I_{\wedge^2}$ the two-particle projector
and $Z=\binom{2d}2+|E(G)|$, we have
\begin{equation}\label{eq:clique}
 \rho_G=\frac{I_{\wedge^2}+T}{Z},\qquad
 F_S(\rho_G)=\frac{2-1/\omega(G)}{Z},
\end{equation}
where $\omega(G)$ is clique number. The formula applies to all the
stated models except that the odd sector uses an input conjugated by
one Majorana flip.

First the maximum of $\langle T\rangle$ on unit decomposable
two-forms is $\mu=1-1/\omega(G)$. On a cross product $u\wedge v$,
$u\in A$, $v\in B$ unit, Cauchy--Schwarz gives
\[
 \frac12\sum_{\{i,j\}\in E}|u_i v_j+u_j v_i|^2
 \le2\sum_{\{i,j\}\in E}x_i x_j,\qquad
 x_i=(|u_i|^2+|v_i|^2)/2 .
\]
For the Motzkin--Straus maximum, merge nonadjacent positive
coordinates onto the one with larger neighbor weight. Linearity at
fixed sum makes this nondecreasing. The remaining clique gives
$1-\sum x_i^2\le\mu$, attained by equal real vectors uniform on
a maximum clique. For a general plane choose an orthonormal basis
diagonalizing the compression of the $A$ projection. Its vectors
have form $\cos\theta_i\,u_i+\sin\theta_i\,v_i$, $i=1,2$, with
unit components on the two sides when nonzero and angles in
$[0,\pi/2]$. Only two cross terms contribute; the sum of their
absolute coefficients is $\sin(\theta_1+\theta_2)\le1$.
The projected norm is at most $\sqrt\mu$ by the triangle inequality.
Such planes are attained by unitary mode changes.

To control pairing write a Gaussian $x=\sum_j x_j$ by particle
number. Project $\Lambda x^{\otimes2}/2=0$ to bidegree $(1,3)$
and wedge the outputs. One term gives $4x_0x_4$ by the degree
operator $\sum_i e_i\wedge\iota_i$, where $\iota_i$ denotes
contraction. The other is
$\sum_i(\iota_i x_2)\wedge e_i\wedge x_2=-2x_2\wedge x_2$.
Thus
\[
 x_2\wedge x_2=2x_0x_4.
\]
This holds also for the unnormalized even component of a displaced
ray by projecting the enlarged identity onto two empty extra modes,
since $\bra{00}(X\otimes X+Y\otimes Y)=0$. For independent components
it follows by homogeneity.

Write $x_2=\sum_j z_j u_j\wedge v_j$ on mutually orthogonal planes,
with $p_j=|z_j|^2$ decreasing. To obtain the decomposition maximize
absolute overlap with an orthonormal pair on the compact space of
pairs. At a nonzero maximum, varying either member into perpendicular
directions with arbitrary complex phase kills every cross coefficient
with the complement. Repeat on the complement. Set $p=\sum p_j$,
$L=1-p$. Orthogonality of the distinct four-forms gives
\[
 p(p-p_1)\le2\sum_{i<j}p_i p_j
        =2|x_0|^2\|x_4\|^2\le L^2/2 .
\]
For $p>0$, $x_2/\sqrt p$ is at trace distance $\sqrt{1-p_1/p}$
from the first plane. Testing $T$ therefore gives
\[
 \langle x,(I_{\wedge^2}+T)x\rangle\le
 p(1+\mu)+\sqrt{p(p-p_1)}
 \le p(1+\mu)+L/\sqrt2\le1+\mu .
\]
This is immediate at $p=0$. The clique plane gives equality,
proving \eqref{eq:clique}. A Majorana exchanges the ordinary orbits
by sign conjugation of the generators.

The identity reward matters even near an optimizing plane.
For a maximum clique of size $h\ge2$ let $U$ be its uniform cross
plane and $V$ the orthogonal cross plane from the normalized
difference of the same two clique labels on both sides.
The paired Gaussian $(t+U)\wedge(1-tV)$ before normalization, with
$u=t^2$, has two-particle mass $1+u^2$ and edge reward
$\mu+2u/h+u^2/2$ by expansion on those labels.
Each factor is a vacuum--pair rotation up to scale on disjoint
modes. For small positive $u$ the edge reward exceeds
$(1+u^2)\mu$; treating the normalized two-particle component as
a Slater determinant would fail.

\subsection{Preparing the hard inputs}
For a CLIQUE instance $2\le h\le d$ set
$f=(2-1/h)/Z$, $g=(2-1/(h-1))/Z$. The gap
$1/(Zh(h-1))$ is inverse polynomial. The state is the uniform
mixture of the two-particle basis list and the edge list.
An edge needs only a Hadamard, flips and controlled flips.
For a circuit asking for $q$ copies, use $\lceil\log_2 Z\rceil$
fresh bits per attempt and discard indices outside the list.
Each attempt succeeds with probability at least $1/2$, exactly
uniformly conditional on success. Cap at
$\lceil\log_2(100q)\rceil$ attempts per copy and supply a fixed
state on exhaustion. The total change in decision probability is
at most $1/100$ by coupling. A polynomial-time tester at these
gaps would decide CLIQUE in bounded-error quantum
polynomial time. For the standard reduction from 3-SAT take one
vertex per literal occurrence, connecting noncontradictory choices
in different clauses; a clique of the number of clauses is
precisely a consistent satisfying choice. This proves the
complexity implication in Theorem~\ref{th:gates}.

\subsection{An approximate support estimate}
We give a different construction for the fixed-gap assertion,
so that the projection onto a large power span need not be
synthesized. Write $R=(R_0+\Pi_{\anti})/2$ for the mean of
the pilot rejection and the first-pair antisymmetric projection on
systems. Its mixed linear bound with $c=2^{-r-1}c_0$ follows as
before from half the sum of the two lower bounds, using
$(1-\lambda)/4\ge1/8$ at $\lambda<1/2$. For the power-$r$
case use the convexity estimate of Section~\ref{sec:column}.

First, for a bipartite state $\xi$ with marginals $\sigma,\beta$
and $D=\xi-\sigma\otimes\beta$, some finite measurement on the
second factor gives
\[
 \E\Tr\sigma_y^2-\Tr\sigma^2
 =\E\|\sigma_y-\sigma\|_2^2\ge\tfrac12\|D\|_2^2-\epsilon
\]
for every $\epsilon>0$. In an eigenbasis of $\beta$ with positive
weights $p_i$, keep a finite set $J$ of mass $u>0$ capturing
$\|D\|_2^2-2\epsilon$ in its square block. Zero rows vanish by
positivity. With equal probabilities resolve the basis there or
use the fourth-root effects of Lemma~\ref{lem:gain}, recording
the choice and the complementary outcome. The first contribution
before averaging includes $\sum_{i\in J}\|D_{ii}\|_2^2/p_i$.
Each phase outcome has probability $u4^{-|J|}$, giving in total
\[
 u^{-1}\left(\left\|\sum_{i\in J}D_{ii}\right\|_2^2+
                    \sum_{i\ne j\in J}\|D_{ij}\|_2^2\right)
\]
by character orthogonality. This proves the gain; the equality is
variance decomposition.

Now allow any state $\omega$ supported on the symmetric space of
$n$ pairs, and write $w=\Tr R\omega_r$ for $n\ge r$ with reference
identities understood. For $F_S(\rho)\le b\le1$, let
\[
 d=\max_{2\le j\le r}\|\omega_j-\sigma\otimes\omega_{j-1}\|_2,\quad
 C=1+(r-1)/\sqrt c,\qquad K=4(r-1)C^2 .
\]
For the two largest eigenvalues $\alpha,\beta'$ of $\sigma$
(padding by zero), $\alpha\beta'\le d$ by evaluating the two-slot
defect on an antisymmetric pair of eigenvectors.
Telescoping gives $\|\omega_r-\sigma^{\otimes r}\|_2\le(r-1)d$.
For a top eigenvector $q$, since
$\|\sqrt R\,\omega_r\|_2^2=\Tr R\omega_r^2\le w$,
\[
 \alpha^r\sqrt c\,d_q\le
 \alpha^r\|\sqrt R\,q^{\otimes r}\|\le(r-1)d+\sqrt w,
 \qquad d_q=\sqrt{1-F_T(q)}.
\]
Comparing the projector of $q$ with model projectors yields
$h\le\alpha(b+d_q)+\beta'$, hence
$x=(h-b)_+\le C(d+\sqrt w)/\alpha^{r-1}$.
When $x>z=(C\sqrt w)^{1/r}$, use $\alpha\ge x>z$ to bound the
second contribution by $z$; also $\alpha\ge b$ in this case.
It follows that
\[
 x\le z+\min\{(Cd)^{1/r},Cd/b^{r-1}\},
\]
omitting the second branch at $b=0$.

At $n\ge2r$ take $\lfloor(n-r)/(r-1)\rfloor+1$ steps, each
measuring the other $j-1$ slots for a maximizing $j$ and discarding
them. The expected $h$ stays fixed, as does the expected rejection
on any $r$ untouched slots at each premeasurement time, by symmetry
and forgetting outcomes on disjoint slots. Purity telescopes, so at
a uniform premeasurement step $\E d^2\le4(r-1)/n+2\epsilon$.
Jensen's inequality and then $\epsilon\downarrow0$ give the initial
bound
\[
 h\le b+e_n+(C^2w)^{1/(2r)},\qquad
 e_n=\min\{(K/n)^{1/(2r)}, b^{1-r}\sqrt{K/n}\}.
\]
Again omit the second branch at zero. For $n<2r$, $e_n\ge1$
because $b\le1$; use the trivial bound without $w$.

\subsection{Contracted powers and coherent flags}
Take $b=g$ on the far side. Average the placements of $R$ over
ordered distinct $r$-tuples among $m$ systems to get $J$.
In Lemma~\ref{lem:subset} replace $B_m$ by $B=(I-J)^{2t}$.
We claim
\begin{equation}\label{eq:contracted}
 p:=\Tr B\rho^{\otimes m}
 \le(g+\bar e_m)^m +m(C^2/(2t+1))^{1/(2r)}.
\end{equation}
Indeed $y=(B\otimes I)v^{\otimes m}$ is symmetric under pair
permutations, and the squared masses $u_i$ after $i$ contractions
with $v$ satisfy $u_0\le p$, $u_m=p^2$. At positive mass the
normalized residual rejection $w_i$ on untouched slots obeys
\[
 u_i w_i\le\langle y,Jy\rangle\le p/(2t+1).
\]
The first inequality uses commutation with the discarded-slot
projections and symmetry of $y$ before contracting. For the second,
$x(1-x)^{4t}\le(1-x)^{2t}/(2t+1)$ on $[0,1]$.
The additive term in the next squared mass is therefore at most
$(C^2 u_iw_i)^{1/(2r)}u_i^{1-1/(2r)}
\le p(C^2/(2t+1))^{1/(2r)}$. Clip each multiplier $g+e_{m-i}$
at one using contractivity. Earlier losses cannot grow. Summing,
using the arithmetic mean and dividing for $p>0$ proves
\eqref{eq:contracted}.

For independent parity components $r=2$ and the quadratic pilot
instead gives $\sqrt c(\alpha d_q)^2\le d+\sqrt w$.
Using $\beta'\le\sqrt d$ gives the same recursion with
$e_n=(1+c^{-1/4})(4/n)^{1/4}$ and final additive term
$m(c(2t+1))^{-1/4}$. Thus for all models here choose
$m=O(\Delta^{-4})$ large enough for Lemma~\ref{lem:subset}.
With $s_*,N,M$ defined there using the new block, take
\[
 t=\left\lceil C^2(2^{14}m/s_*)^{2r}\right\rceil,\qquad
 L=\lceil64/s_*\rceil ,
\]
enlarging $C$ if necessary. Accept with effect $I-(I-M)^{2L}$.
On the far side $\E M\le s_*e^{-32}+s_*/2^{14}\le s_*/8192$,
so the error is at most $130/8192$ by $I-(I-M)^{2L}\le2LM$.
Each model power is still fixed by $B$, hence $M\ge s_*Q$ on
using the same count projection as before. With $D=(I-M)^L$,
$\|DQ\|_\infty^2\le\|DMD\|_\infty/s_*\le1/((2L+1)s_*)$.
The near error is at most $(1/\sqrt{128}+1/8)^2$ as before.

In Jordan--Wigner coordinates $c_{2j-1}=Z_{<j}X_j$ and
$c_{2j}=Z_{<j}Y_j$. A Bell basis change on corresponding qubits
diagonalizes all doubled Pauli factors, so reversible addition of
$2n$ signs tests \eqref{eq:majorana}. Sector projections commute
with its kernel and can be checked coherently in sequence.
Compute the extra bit of $V$ by controlled flips; after the enlarged
test invert the encoding and require clean return. For independent
components compute parity labels coherently, flag unlike parities
as automatic acceptance and use the kernel flag for like parities.
Uncompute the labels on the compressed path. The antisymmetric
branch uses a controlled swap.

Prepare uniform tuple and branch labels, compute the pass bit,
copy it, undo the computation and invert label preparation. Requiring
pass and all workspace returns gives amplitude $I-J$.
With $t$ fresh flags and workspaces the all-pass effect is $B$.
Now keep the uniform subset label as orthogonal information. The
resulting unitary $U$ has pass effect $M$ on zero workspace.
Record failure between $U$ and $U^*$ in a fresh bit and require
clean workspace return to get amplitude $I-M$. Repeating $L$ times
with fresh flags and complementing all-success gives the desired
effect on the same input copies.

The subset count is at most $(eN/m)^m$, and
$s_*\ge(3\Delta/4)^m$. Thus even enumeration costs at most
$\exp(O(\Delta^{-4}\log(2/\Delta)))$ times a polynomial in modes
and rational threshold bit lengths, including $t,L$. One can
round thresholds inward retaining half the gap and use rational
upper bounds on the constants. Uniform finite labels use prefix
counts and two-level rotations. For $G$ elementary gates use
standard universal gate synthesis to operator error $1/(200G)$
per gate, with polylogarithmic overhead in $G$. Telescoping adds
at most $1/100$ to decision probabilities, keeping both errors below
$1/16$. This completes Theorem~\ref{th:gates}.

\section{Zero, interior and vanishing thresholds}\label{sec:lower}

We use trace distance $T(\rho,\tau)=\|\rho-\tau\|_1/2$, which
bounds the difference in any outcome probability. The lower bounds
allow arbitrary joint measurements.

\subsection{Exactly zero versus a positive floor}
Put $W=\overline{\operatorname{span}}S$. Then $F_S(\rho)=0$ if
and only if $\rho$ is supported on $W^\perp$, since $\sqrt\rho$
must annihilate every model ray. If $W=\HH$ the far promise is
empty and zero copies suffice. Otherwise the cost at $g=0$ is
$\Theta(1/\Delta)$ as $\Delta\downarrow0$. Measure the projection
onto $W$ on each copy. Near input hits with probability at least
$\Delta$; far input never hits. Conversely compare a unit
$z\in W^\perp$ to $\sqrt{1-\Delta}\,z+\sqrt\Delta\,s$ for
$s\in S$. The $N$-copy trace distance is
$\sqrt{1-(1-\Delta)^N}\le\sqrt{N\Delta}$.

Products, Schmidt and MPS rays, Weyl stabilizers, cosets including
singletons, and the ordinary fermionic union contain bases.
Displacements include occupation rays, and coherent rays span by
the holomorphic kernels. A specified fermionic parity in full Fock
space has the opposite sector as a complement; restricting the
ambient space to that parity removes the complement. Centered
bosons have at least the odd subspace as a complement.

At any $0<g<f\le3/4$, a mixed lower bound in sufficiently large
ambient dimension is $\Omega(f/\Delta^2)$. Give a known model ray
weight $g$ or $f$ and distribute the remaining mass uniformly on
the same $m\ge(1-g)/g$ orthogonal directions in its complement.
The model score equals the largest eigenvalue. The affinity is
$\sqrt{fg}+\sqrt{(1-f)(1-g)}$; its deficit is at most
$\Delta^2(1/f+1/(1-g))/2\le3\Delta^2/f$ by rationalizing the
square-root differences. Tensorization and Cauchy--Schwarz bound
trace distance by $\sqrt{6N\Delta^2/f}$. For every fixed interior
$g\in(0,1)$ the same calculation with a constant depending on $g$
gives $\Omega_g(\Delta^{-2})$. This matches the separated rows of
Table~\ref{tab:bounds} in the worst case at such thresholds.

\subsection{Pure inputs at an interior threshold}
At $g=1/2$ the same quadratic lower bound holds even on pure inputs
whenever some unit vector has score at most $1/2$. The score is
continuous by the operator distance of pure projectors, so a path
to a model ray gives a unit $x$ of score exactly $1/2$. Choose a
ray $s$ of squared overlap in $[1/2-\Delta/4,1/2]$ and align phases.
Along the great circle from $x$ toward $s$, the squared overlap
has derivative $\sin(2(\theta-t))$ at angle $t$, where
$\theta=\arccos|\langle x,s\rangle|$. For
$0<\Delta\le1/16$ and $0\le t\le2\Delta$ this is at least $3/4$
since $|\cos(2\theta)|\le\Delta/2$. Moving by $2\Delta$ reaches
the near side at tensor-power trace distance at most
$2\sqrt N\,\Delta$.

Here are witnesses. For rank $\chi$ use a maximally entangled
adjacent pair of rank $2\chi$ and product padding. For fermions
use $(\ket{\varnothing}+\ket{1234})/\sqrt2$. In four modes the
pairing identity in Section~\ref{sec:gates} gives
$2|x_0|\|x_4\|\le\|x_2\|^2$ by pairing complementary two-form
coefficients. Hence $(|x_0|+\|x_4\|)^2\le1$, also for the even part
of the displaced or independent model. For a fixed odd sector
vacuum itself suffices. A one-mode single photon has score at most
$1/2$ against every Gaussian: the parity expectation of a Gaussian
is positive by the Fourier transform of
$\exp(-x^\top\Re A\,x)$ at $2\Im b$, so its odd mass is at most
$1/2$. See Iyer et al.\ \cite[Section~9]{Iyer} for the ordinary
Gaussian lower bounds and witnesses.

For $n$ prime-dimensional systems of fixed local dimension $p$,
there are at most $p^{2n^2+n}$ stabilizer rays by listing $n$
generators and their joint eigenvalues. In dimension $D$ a uniform
complex unit vector exceeds squared overlap $1/2$ with a fixed ray
with probability $2^{1-D}$, by normalizing independent complex
Gaussians and integrating the first exponential variable. A union
bound suffices at $D=p^n$ for large $n$. For cosets take a trivial
multiplier on groups of growing order $D$. A subgroup needs at most
$\log_2 D$ generators by successive doubling, admits at most $D$
one-dimensional characters by orthogonality and has at most $D$
cosets. The same union bound applies, including for nonabelian
groups.

\subsection{A rank lower bound uniform down to every positive threshold}
\begin{theorem}\label{th:spike}
For every $\chi\ge1$, $0<g\le1/2$ and $0<\Delta\le1/16$,
the worst-case pure Schmidt test and hence the mixed test and the
open-chain problem require $\Omega(\chi/\Delta^2)$ copies.
The absolute constant is independent of how fast $g$ tends to zero.
The local dimensions may grow with $\chi/g$.
\end{theorem}
\begin{proof}
We use the purification theorem of Chen, Wang and Zhang
\cite[Theorem~1.1, Corollary~1.2]{CWZ}: for a property of the
left state, supplying arbitrary purifications with a sufficiently
large right space cannot reduce the sample requirement. Our
promise includes all purifications, since the score is the leading
$\chi$ eigenvalue sum.

Let $d=\lfloor\chi/g\rfloor\ge2\chi$, $t=dg/\chi\ge1/2$, and
$\lambda=2\Delta/[t(1-\chi/d)]\le8\Delta$. Compare
\[
 \sigma=(tI_d/d)\oplus(1-t),\qquad
 \sigma_P=t[(1-\lambda)I_d/d+\lambda P/\chi]\oplus(1-t),
\]
with $P$ a uniform rank-$\chi$ projection drawn once for all
copies. Omit a zero final block. Since $1-t<g/\chi=t/d$, the
leading sums are $g$ and $g+2\Delta$.
Set $\Sigma=\sigma^{\otimes N}$, $\mu=\E_P\sigma_P^{\otimes N}$
and $C=Nt\lambda^2$. For independent $P,Q$,
\begin{equation}\label{eq:spike}
 \begin{aligned}
 T(\Sigma,\mu)^2
 &\le\tfrac14(\Tr\Sigma^{-1}\mu^2-1)\\
 &\le\tfrac14\left(\E\exp\left[C\left(
              \frac{d\Tr(PQ)}{\chi^2}-1\right)\right]-1\right).
 \end{aligned}
\end{equation}
The first step is weighted trace Cauchy--Schwarz on
$|\mu-\Sigma|$. For the second expand the square and factor the
tensor trace, using
$\Tr\sigma^{-1}\sigma_P\sigma_Q
=1+t\lambda^2(d\Tr(PQ)/\chi^2-1)$ and $1+x\le e^x$.

Fix $P$ and generate a frame $u_i$ of $Q$ by successive uniform
choices on the remaining sphere of complex dimension $d_i=d-i+1$.
Write $X_i=u_i^*Pu_i$ and $S_i=\sum_{l\le i}X_l$.
The compression of $P$ has eigenvalues $0\le a_j\le1$ of sum
$b_i=\chi-S_{i-1}$. For $0\le y\le d_i/2$,
\[
 \E[e^{y(X_i-b_i/d_i)}\mid\text{past}]
 \le e^{-yb_i/d_i}\prod_j(1-ya_j/d_i)^{-1}
 \le \exp(y^2\chi/d_i^2).
\]
A standard complex Gaussian has uniform direction independent of
its squared radius of mean $d_i$. Jensen over this radius and the
independent unit-mean exponential squared moduli give the first
bound. For the second use $-\log(1-x)-x\le x^2$ on $[0,1/2]$
and $\sum a_j^2\le\chi$. Iterating
$S_i=(1-1/d_i)S_{i-1}+\chi/d_i+(X_i-b_i/d_i)$ gives
\[
 S_\chi-\chi^2/d
 =\sum_{i=1}^\chi\frac{d-\chi}{d-i}(X_i-b_i/d_i).
\]
For $C\le\chi/8$, take $y_i=(Cd/\chi^2)(d-\chi)/(d-i)\le d_i/2$.
Iterating the conditional bounds backwards makes the expectation
in \eqref{eq:spike} at most $\exp(4C^2/\chi^2)\le16/15$.
Thus $N\le\chi/(512\Delta^2)$ gives distance below $1/3$.
Purification proves the claim and product padding transfers it
to any chain length.
\end{proof}

\begin{corollary}\label{cor:smallgauss}
For every $0<g\le1/8$ and $0<\Delta\le1/64$ the Gaussian
models of Table~\ref{tab:bounds} require $\Omega(\Delta^{-2})$
copies on mixed inputs in the worst case, even if $g=o(\Delta)$.
\end{corollary}
\begin{proof}
Suppose model-preserving unitaries preserving a subspace act
transitively on its unit sphere. Let $\kappa$ be the supremal
squared projection of model rays into it. A state supported there
has score $\kappa\|\rho\|_\infty$: rotate projected directions
of an approximating model sequence to a leading eigenvector.
Take dimension at least $1/g+1$ in advance, then apply the rank-one
mixed construction of \eqref{eq:spike} at $g/\kappa,\Delta/\kappa$.
It fits whenever $\kappa\ge1/4$.

For odd fermions use the one-particle space; for even fermions
wedge one fixed occupied mode with the one-particle space on the
others. Unitary mode changes show $\kappa=1$, also for the union
and displacements. For coherent and full bosonic rays use the
one-photon space: unit displacement gives squared projection
$e^{-1}$. For centered bosons tensor one photon in a fixed extra
mode with the one-photon space of the remaining modes. The centered
function $\sqrt{1-u^2}\exp(u z_0 z_1)$ at $u=1/\sqrt2$ has
squared projection $(1-u^2)u^2=1/4$ by the monomial expansion.
Unitary changes on the remaining labels act unitarily in each
degree and preserve the families by substitution.
\end{proof}

\subsection{What follows from spectral lower bounds}
At $g=1/2$, O'Donnell and Wright \cite[Theorem~4.2]{OWS} already
give the linear rank dependence: take $d=2\chi$ and compare uniform
spectrum with alternating $(1\pm2\Delta)/d$. The leading sums are
$1/2$ and $1/2+\Delta$. Theorem~\ref{th:spike} allows arbitrarily
smaller positive $g$, which a fixed proportional rescaling of
these two sums cannot do. Its direct exponential-moment proof
avoids a Schur expansion. In fact the same order can also be
derived from \cite[Corollary~4.5]{OWS}, as follows.

For $x=d(\operatorname{spec}(\tau)-\mathbf1/d)$ let
$p_j(x)=\sum_i x_i^j$, $z=eN/d^2$, $q=z\|x\|_2^2<1$.
In the Schur expansion of the chi-squared divergence from the
uniform spectrum, the content product
$\prod_{(i,j)\in\nu}(d+j-i)$ is at least $(d/e)^{|\nu|}$:
each column has geometric mean at least $(d!)^{1/d}\ge d/e$.
Bounding the falling factorial by $N^{|\nu|}$ and using the
Cauchy identity for Schur polynomials gives
\[
 1+\chi^2_{\rm div}\le\sum_\nu z^{|\nu|}s_\nu(x)^2
 =\exp\left(\sum_{j\ge2}z^j p_j(x)^2/j\right)
 \le\exp(q^2/(1-q)).
\]
Here $p_1=0$ and $|p_j|\le\|x\|_2^j$ for $j\ge2$.
For $\tau=(1-\lambda)I_d/d+\lambda P/\chi$,
$q=eN\lambda^2(1/\chi-1/d)$. Unitary averaging leaves only the
Schur label for spectral discrimination \cite{OWS}, and adding the
known common tail by a channel cannot help. This gives the same
small-$g$ scaling for small enough $N\Delta^2/\chi$.

For growing $\chi$ at $g=1/2$, stronger consequences are available.
For example Fanizza, O'Donnell and Wadhwa
\cite[Theorem~1.4]{FOW} give a rank test lower bound at fixed
separation $\epsilon>0$ in dimension $2(\chi-1)$, with rank cap
$\chi-1$. In the far case the discarded mass is at least $\epsilon$:
renormalizing the head exhibits a rank-constrained state at trace
distance equal to that mass. For $s=4\Delta/\epsilon\le1/4$
make blocks of a singleton of mass $1/2+2\Delta-s$, a block
$s\tau$ for the hard state $\tau$, and the remaining $1/2-2\Delta$
spread uniformly so each entry is at most $\Delta/\chi$.
The leading $\chi$ sum is at least $1/2+2\Delta$ in the low-rank
case and at most $1/2+2\Delta-s\epsilon+\Delta\le1/2$ otherwise.
After localization by \cite{CWZ}, simulate $N$ copies by sampling
the labels and using $\lceil12Ns\rceil$ real copies of $\tau$,
with overflow probability at most $1/12$ by Markov's inequality.
Starting at error $1/16$ gives error below $1/3$. This yields
$\Omega_\eta(\chi^{2-\eta}/\Delta)$ for each $0<\eta<1$,
large $\chi$ and small enough $\Delta$ depending on $\eta$.

Wang \cite[Theorems~5.22--5.23]{Wang} gives stronger rank and
pure Schmidt membership bounds. For an interior threshold, a
useful further consequence comes from the \emph{ensembles} in
\cite[Theorem~4.2, (17)--(18), proof of Theorem~5.14]{Wang}.
At $d=\chi$ and precision $\epsilon=4\Delta$, their trace distances
$T(\tau,I/\chi)$ lie with probability at least $0.99$ on each
side in intervals separated by at least $3\epsilon$. Truncate the
intervals to $[0,1]$, let $u$ be the upper end of the lower one
and put $\alpha=1/[2(1+u)]\in[1/4,1/2]$. Apply the channel
\[
 \tau\longmapsto\alpha\tau\oplus\alpha I_\chi/\chi
               \oplus(1-2\alpha) I_{2\chi}/(2\chi).
\]
The last entries are at most $\alpha/\chi$, so the leading sum
is exactly $\alpha(1+T(\tau,I/\chi))$, by collecting the excesses
above $\alpha/\chi$. Thus the two sides map to at most $1/2$ and
at least $1/2+3\Delta$. The channel cannot increase the distance
of the ensemble averages, and the exceptional probability leaves
a constant decision gap. By \cite{CWZ}, the resulting pure Schmidt
lower bound for large $\chi$ and small $\Delta$ is
\[
 \Omega\left(\frac{\chi^2}
 {\Delta^2\log^2\chi\,\max\{1,\Delta^2\log^2\chi\}}\right).
\]
This reduction concerns the fixed interior threshold. The block
weights do not scale to $g=o(\Delta)$.

\section{Two imperfect ensembles at fixed small bond}\label{sec:length}

\begin{theorem}\label{th:length}
For every integer $\chi\ge2$, all sufficiently large $k$ and
$0<\Delta\le1/4096$, testing open-chain MPS fidelity at $g=1/2$,
$f=1/2+\Delta$ requires
\begin{equation}\label{eq:length}
 \Omega\bigl(k/(\Delta\log(2k))\bigr)
\end{equation}
copies, even for pure inputs and two-sided error $1/3$. The constants
and the lower cutoff on $k$ can be chosen independently of $\chi$.
Local dimensions $2\chi$ suffice.
\end{theorem}

\subsection{Where the fixed-bond case enters}
For a product of an adjacent pair and an arbitrary suffix the
squared MPS score is the pair's rank-$\chi$ score times the
suffix MPS score. Indeed, contracting any candidate against the
input pair costs a norm factor at most the square root of the
pair score, by the candidate's first-site left support. Later
prefix ranks cannot increase. Conversely, use the product of the
best approximations. This argument iterates over adjacent pairs.

For exact pure membership versus trace distance $\epsilon$,
Soleimanifar and Wright \cite[Theorems~12 and 14]{SW} obtain
$O(k\chi^2/\epsilon^2)$ and $\Omega(\sqrt k/\epsilon^2)$ bounds;
their lower bound uses products of pairs. Wang
\cite[Theorem~5.24]{Wang} gives a two-sided lower bound
$\Omega(n\chi^2/(\epsilon^2\log^2(n\chi)))$ for sufficiently
large $n,\chi$ with $\chi\ge C\log n$,
$\epsilon^2\log^2(n\chi)\le cn$ and $\epsilon\le1/2$.
Take $n=k-2$, prepend one known pair of score $a=1/2+\Delta$
and set $\epsilon^2=\Delta/a$. The exact side becomes $a$ and
the far side is at most $a(1-\epsilon^2)=1/2$.
This already implies \eqref{eq:length} for
$C\log k\le\chi\le k$ and large $k$, while for $\chi>k$ the
alternating spectral example of \cite[Theorem~4.2]{OWS} suffices
by purification and padding. The remaining range includes every
fixed $\chi\ge2$. We use moment matching as in the spectral
approach, but switch the \emph{type} of pair with the sign of an
interpolation coefficient. This keeps the mean loss visible while
canceling the low-degree terms in the tensor states.

\begin{proof}[Proof of Theorem~\ref{th:length}]
Put $m=\lfloor k/2\rfloor-1$ and
$l=\lceil\log_2(128m)\rceil$. Reserve one pair for calibration.
In each other pair prepare
$\sum_j\sqrt{p_j}\,\zeta_j\ket{jj}$ with independent uniform
phases, drawn once for the input and shared across copies.
At scale $s\le1/2$ give label zero mass $1-s$. In type A spread
$s$ uniformly over a random subset of $\chi-1$ of the other
$2(\chi-1)$ labels; in type B spread $s$ uniformly over all
these labels. The two pair scores are $1$ and $1-s/2$.

For $0\le j\le l$ put $x_j=1+4j^2$ and
$\lambda_j=\prod_{i\ne j}(-x_i)/(x_j-x_i)$.
Polynomial interpolation at zero gives
\[
 \operatorname{sign}\lambda_j=(-1)^j,\qquad
 \sum_j\lambda_j=1,\qquad
 \sum_j\lambda_j x_j^q=0\quad(1\le q\le l).
\]
Moreover $\lambda_0=\prod_{i=1}^l(1+1/(4i^2))\le e^{1/2}<2$
since $\sum_{i\ge1}i^{-2}\le2$, and for $j>0$,
\[
 \frac{|\lambda_j|}{\lambda_0}
 =\frac1{1+4j^2}\prod_{\substack{1\le i\le l\\i\ne j}}
                 \frac{i^2}{|i^2-j^2|}
 =\frac{2(l!)^2}{(1+4j^2)(l+j)!(l-j)!}
 \le\frac1{2j^2}.
\]
Thus $\sum|\lambda_j|<4$.

Let $Z=\sum_j|\lambda_j|/x_j\in[1,4)$, choose $j$ with
probability $|\lambda_j|/(Zx_j)$, and put $s_j=32Z\Delta x_j/m$.
The plus experiment uses A for positive $\lambda_j$ and B for
negative $\lambda_j$; the minus experiment reverses this rule.
All pair choices are independent. For large $m$,
$s_{\max}\le128\Delta(1+4l^2)/m\le1/2$.

Let $L_\pm$ be the sum of pair losses, each either zero or $s_j/2$,
with means $\mu_\pm$. The positive and negative absolute coefficient
sums are at most $5/2$ and $3/2$, respectively. Therefore
\[
 \mu_--\mu_+=16\Delta,\quad 0\le\mu_+\le24\Delta,\quad
 \mu_-\le40\Delta,\qquad
 \Var L_\pm\le(s_{\max}/2)\mu_\pm .
\]
The probability of deviation by more than $\Delta$ is at most
$2560(1+4l^2)/m\le1/32$ for sufficiently large $m$ by Chebyshev.
For example $m\ge2^{30}$ suffices: for $2^a\le m<2^{a+1}$ use
$l\le a+8$, and $(1+4(a+8)^2)/2^a$ decreases for $a\ge30$.
On the good events, the plus product is at least
$1-L_+\ge1-\mu_+-\Delta$. The minus product is at most
$e^{-L_-}\le1-\mu_+-14\Delta$ by $e^{-x}\le1-x+x^2/2$
at $x=\mu_++15\Delta\le40\Delta$. Set the reserved pair score to
\[
 f_*=\frac{1/2+2\Delta}{1-\mu_+-\Delta}\in[1/2,1).
\]
Spread $f_*$ uniformly over $\chi$ labels and the rest uniformly
over another $\chi$. The two full scores on the good events are
at least $1/2+2\Delta$ and at most
$1/2+2\Delta-13\Delta f_*\le1/2$. Both ensembles are strictly
imperfect because $f_*<1$. Pad an odd site by a fixed vector.

It remains to compare the averaged \emph{quantum} states on $N$
copies. Averaging the phases kills cross terms of different
occupancies, leaving each occupancy as one pure symmetric word
with its multinomial weight. Conditional on $h$ nondistinguished
hits, the resulting block $\Gamma_{A,h}$ or $\Gamma_{B,h}$ has
trace one and is independent of $s$. These blocks coincide for
$h=0,1$: one rare label is uniform after subset averaging, with
the same coherent sum over its positions. The difference of
the two one-pair averages is
\[
 \sum_{h=2}^N\binom Nh(\Gamma_{A,h}-\Gamma_{B,h})
 \sum_j\frac{\lambda_j}{Zx_j}s_j^h(1-s_j)^{N-h}.
\]
After expansion every term of total degree $d$ from $h$ through
$l+1$ vanishes by the moment of degree $d-1$. For $d=l+2$ the
moment is $(-1)^l\prod_j x_j$, by interpolation of $x^{l+1}$.
The signed weights have absolute sum one. Each block difference
has half trace norm at most one, so the trace distance is at most
\[
 \sum_{d>l+1}\binom Nd(2s_{\max})^d,
\]
using $\binom Nh\binom{N-h}{d-h}=\binom Nd\binom dh$.
If $N\le l/(32s_{\max})$, each term is bounded by $4^{-d}$
since $\binom Nd\le(3N/d)^d$. Tensoring $m$ independent pairs
costs a factor at most $m$ by telescoping. The total is at most
$m/(3\cdot4^{l+1})<1/32$. Yet an error-$1/3$ test would separate
the averaged decisions by at least $1/3-2/32$, allowing arbitrary
answers on exceptional events. This contradiction and
$l/(32s_{\max})\ge m/(20480\Delta l)$ prove \eqref{eq:length}.
\end{proof}

The slack on the near side here and in Theorem~\ref{th:spike}
also gives high-rank examples. In finite ambient dimension
$D\ge1/g$ apply the channel
$\rho\mapsto(1-\Delta)\rho+\Delta I/D$. It transforms the score
to $(1-\Delta)F_S(\rho)+\Delta/D$, preserving the promises from
$F_S\ge g+2\Delta$ and $F_S\le g$. Local padding first can make
$D$ arbitrarily large without changing the original score.

\section{Remaining questions and reproducibility}

The general minimax gap exponent remains open. At a fixed positive
floor, the separation argument excludes low positive excitation
counts; continuous models can instead have tangent directions in
the one-excitation kernel. Whether the logarithm is necessary there
remains open. For mixed MPS testing the gap between the nearly
linear and quadratic length powers persists at fixed small bond
and fixed interior gap. The best universal constant for optical
purity in \eqref{eq:optical} is also unknown.

The program \texttt{verify\_certificates.py} exhausts the finite
groups and label conjugations in Section~\ref{sec:optics}. It also
computes both optical examples and checks finite instances of the
conditioning, rank, circuit and moment estimates.

\end{document}